\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\id}{\operatorname{id}}

\newcommand{\lean}[1]{\texttt{#1}}
\title{Excluding Minors Drawn with One Crossing: Local Certification with $O(\log n)$ Bits}
\hypersetup{pdftitle={Excluding Minors Drawn with One Crossing: Local Certification with O(log n) Bits},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a proof labelling scheme a prover gives every vertex of a connected graph a label, and every vertex accepts or rejects after it has seen its own label and the labels of its neighbours. If the graph has the property in question, some labelling is accepted by all vertices, and otherwise every labelling is rejected by at least one vertex. Which classes of graphs without a fixed minor $H$ have such a scheme with labels of $O(\log n)$ bits on $n$-vertex graphs is open in general. For planar $H$ this is known, since the treewidth is then bounded. We study nonplanar $H$ that are minors of a graph drawn in the plane with one crossing. We show that labels of $O(\log n)$ bits suffice for every such $H$ that is $4$-connected, for every such $H$ without a $K_{3,4}$ minor, and for $K_{3,4}$ itself. This includes $K_5$, $K_{3,3}$ and infinitely many further graphs, also graphs $H$ that are not $3$-connected. The graphs without an $H$ minor are built from planar graphs and graphs of bounded treewidth by gluing along at most three vertices, where edges between the glued vertices may be missing. We show that these missing edges can be represented by paths of the graph such that every vertex is responsible for a bounded number of them. If $H$ is not $4$-connected, an $H$ minor can be spread over several parts. Then we replace each planar part of large treewidth by one fixed planar graph, and the vertices check the remaining regions of bounded treewidth. The main step of the bound on the number of paths is also proved in Lean.
\end{abstract}

\section{Introduction}

In a \emph{proof labelling scheme} for a graph class, a prover gives every vertex of a connected $n$-vertex graph $G$ a label. Every vertex sees its own identifier and label and those of its neighbours, and accepts or rejects. If $G$ is in the class, some labelling makes all vertices accept. If not, at least one vertex rejects under every labelling. Identifiers are distinct numbers from $[n^{O(1)}]$. The measure of quality is the size of the largest label in bits.

Planar graphs can be certified with labels of $O(\log n)$ bits, and this is optimal up to a constant factor~\cite{planar}. Labels of $O(\log n)$ bits also suffice for graphs on a fixed surface~\cite{genus,surfaces}. Planar graphs are the graphs without a $K_5$ or $K_{3,3}$ minor, and a natural question is for which graphs $H$ the class of $H$-minor-free graphs can be certified with $O(\log n)$ bits. In~\cite{bfp} this was proved for several small graphs $H$. If $H$ is planar, the $H$-minor-free graphs have bounded treewidth~\cite{rs}, and every property that can be expressed in monadic second-order logic, such as $H$-minor-freeness, can be certified with $O(\log n)$ bits on graphs of bounded treewidth~\cite{meta}. For the two smallest nonplanar cases, $K_5$ and $K_{3,3}$, labels of $O(\log n)$ bits were given in~\cite{first}.

We consider nonplanar graphs $H$ that are minors of a graph that can be drawn in the plane with one crossing. For these graphs the structure of the $H$-minor-free graphs is known~\cite{onecrossing}: they are built from planar graphs and graphs of bounded treewidth by gluing along at most three vertices.

\begin{theorem}\label{thm:cross}
Let $H$ be a $4$-connected graph that is a minor of a graph that can be drawn in the plane with one crossing. The class of $H$-minor-free graphs has a proof labelling scheme with labels of $O(\log n)$ bits, where the constant depends on $H$.
\end{theorem}

Examples of such nonplanar $H$ are $K_5$, $K_6$ without two disjoint edges, and every $4$-connected planar triangulation together with an edge that crosses one of its edges. If $H$ is only $3$-connected, we need a condition on its separators with three vertices. For a set $S$ of three vertices of $H$ and a union $X$ of components of $H-S$, the pair $(X,S)$ is \emph{flat} if the graph $H[X\cup S]$ without the edges inside $S$, together with a new vertex joined to the three vertices of $S$, is planar. Then $H[X\cup S]$ with all edges inside $S$ can be drawn in a disc with $S$ on its boundary. We call $H$ \emph{one-sided} if for every set $S$ of three vertices and every partition of the components of $H-S$ into two nonempty classes with the unions $X$ and $Y$, at least one of $(X,S)$ and $(Y,S)$ is flat.

\begin{theorem}\label{thm:one}
Let $H$ be a $3$-connected one-sided graph that is a minor of a graph that can be drawn in the plane with one crossing. The class of $H$-minor-free graphs has a proof labelling scheme with labels of $O(\log n)$ bits, where the constant depends on $H$.
\end{theorem}

Every $4$-connected graph is one-sided, since it has no such $S$. Every $3$-connected graph without a $K_{3,4}$ minor is one-sided as well (Lemma~\ref{lem:onesided}). The graph $K_{3,4}$ is a minor of a graph drawn with one crossing, but it is not one-sided: two of the four vertices of degree $3$ are on each side. It is covered by the next theorem. Let $K_{3,4}^+$ be $K_{3,4}$ with one additional edge between two vertices of the side with three vertices.

\begin{theorem}\label{thm:k34}
For $H=K_{3,4}$ and for $H=K_{3,4}^+$ the class of $H$-minor-free graphs has a proof labelling scheme with labels of $O(\log n)$ bits.
\end{theorem}

The next theorem needs no condition on the connectivity of $H$.

\begin{theorem}\label{thm:all}
Let $H$ be a graph without a $K_{3,4}$ minor that is a minor of a graph that can be drawn in the plane with one crossing. The class of $H$-minor-free graphs has a proof labelling scheme with labels of $O(\log n)$ bits, where the constant depends on $H$.
\end{theorem}

As in all theorems, the input graph $G$ is connected. The graph $H$ can have cut vertices and separating pairs, and it need not be connected. Examples are the cycle with eight vertices together with its four long diagonals, $K_5$ or $K_{3,3}$ with one planar graph glued to it at one vertex, and a disjoint union of $K_5$ with planar graphs.

\begin{corollary}\label{cor:cases}
Labels of $O(\log n)$ bits suffice for the class of $H$-minor-free graphs, where the constant depends on $H$, in each of the following cases.
\begin{enumerate}[(a)]
\item $H$ has at most five vertices.
\item $H$ is a minor of a planar graph $P$ with three vertices $x,y,z$ on a common face, together with two new vertices that are joined to $x$, $y$ and $z$. An example is $K_{3,3}$ with any additional edges on one of its two sides.
\end{enumerate}
\end{corollary}

\begin{proof}
For (a), the only graph with at most five vertices that is not planar is $K_5$, which can be drawn with one crossing. For $K_5$ the bound is also proved in~\cite{first}. The planar ones are covered by~\cite{rs,meta}. For (b), the two new vertices can be drawn in the face of $P$ with $x$, $y$ and $z$ with one crossing, and $H$ has no $K_{3,4}$ minor by Lemma~\ref{lem:onesided}(b).
\end{proof}

Table~\ref{tab} compares these bounds with those known before, to our knowledge the best.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Excluded minor $H$ & Previous best bound & This paper\\
\midrule
$H$ planar & $O(\log n)$ \cite{rs,meta} & \\
$K_5$, $K_{3,3}$ & $O(\log n)$ \cite{first} & \\
$H$ nonplanar as in Theorem~\ref{thm:cross}, $H\ne K_5$ & $O(n\log n)$, whole graph & $O(\log n)$\\
$H$ nonplanar as in Theorem~\ref{thm:one}, $H\ne K_5,K_{3,3}$ & $O(n\log n)$, whole graph & $O(\log n)$\\
$K_{3,4}$, $K_{3,4}^+$ & $O(n\log n)$, whole graph & $O(\log n)$\\
$H$ nonplanar as in Theorem~\ref{thm:all}, $H\ne K_5,K_{3,3}$ & $O(n\log n)$, whole graph & $O(\log n)$\\
\bottomrule
\end{tabular}
\caption{Label sizes in bits for the class of $H$-minor-free $n$-vertex graphs. In the bound marked ``whole graph'' every label describes the whole graph.}\label{tab}
\end{table}

\paragraph{Ideas.} The parts from which $G$ is built can be certified with known methods, but edges between glued vertices can be missing in $G$, and then no message can be sent over them. As in~\cite{first} we represent a missing edge by a path through a part that is glued there. The difficulty is the number of these paths at a vertex. For $K_5$ there are always several parts at a set of three vertices, and the paths can be divided between them. Here this is not the case. We use instead that two nested separators with three vertices in a $3$-connected graph are linked by three disjoint paths. So a path request between two vertices of a separator has two routes through a part, and they share a further part only if one of the two vertices has all its neighbours there. A potential function then shows that the number of requests stays bounded at every depth.

For $4$-connected $H$ it suffices that no part contains an $H$ minor. For $3$-connected $H$ this is not enough, since a minor can use several parts. If a planar part has large treewidth, it contains every flat piece of $H$ as a minor in any prescribed position. So for a one-sided $H$ everything behind such a part can be replaced by one fixed planar graph $Q$. What remains are regions of bounded treewidth in which $H$-minor-freeness can be checked by~\cite{meta} (Figure~\ref{fig:regions}). For $K_{3,4}$, which is not one-sided, we show that the graphs without this minor are one-sided in the places where it matters. If $H$ is not $3$-connected, we show that for each way to divide $H$ at a set of at most three vertices one can choose a part of $H$ that stays in its place, while the rest of $H$ is moved into $Q$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
 big/.style={draw,rectangle,minimum size=5.5mm,inner sep=0pt,line width=.6pt,fill=white},
 sm/.style={draw,circle,minimum size=4.2mm,inner sep=0pt,line width=.6pt,fill=white},
 qq/.style={draw,dashed,rectangle,minimum size=5.5mm,inner sep=0pt,line width=.6pt,fill=white},
 reg/.style={fill=black!12,draw=none,rounded corners=6pt}]
\begin{scope}
\node[font=\small\bfseries] at (-2.1,0.25) {a};
\fill[reg] (-2.0,-0.75) rectangle (0.0,-2.75);
\fill[reg] (0.75,-0.75) rectangle (2.05,-1.75);
\node[big] (r) at (0,0) {};
\node[sm] (a) at (-1,-1.15) {};
\node[sm] (b) at (-1.6,-2.3) {};
\node[sm] (c) at (-0.45,-2.3) {};
\node[big] (d) at (-1.6,-3.5) {};
\node[big] (e) at (-0.45,-3.5) {};
\node[sm] (f) at (1.4,-1.25) {};
\node[big] (g) at (1.4,-2.3) {};
\node[big] (h) at (1.4,-3.5) {};
\draw (r)--(a) (a)--(b) (a)--(c) (b)--(d) (c)--(e) (r)--(f) (f)--(g) (g)--(h);
\end{scope}
\begin{scope}[xshift=6cm]
\node[font=\small\bfseries] at (-2.1,0.25) {b};
\fill[reg] (-2.0,-0.75) rectangle (0.0,-2.75);
\node[qq] (r) at (0,0) {$Q$};
\node[sm] (a) at (-1,-1.15) {};
\node[sm] (b) at (-1.6,-2.3) {};
\node[sm] (c) at (-0.45,-2.3) {};
\node[qq] (d) at (-1.6,-3.5) {$Q$};
\node[qq] (e) at (-0.45,-3.5) {$Q$};
\draw (r)--(a) (a)--(b) (a)--(c) (b)--(d) (c)--(e);
\end{scope}
\end{tikzpicture}
\caption{(a) A tree of pieces. Large planar pieces are drawn as squares, small pieces as circles, and the two regions are shaded. Each edge stands for a set of three common vertices. (b) For the check of the left region, each large piece next to it is replaced by a copy of the planar graph $Q$.}\label{fig:regions}
\end{figure}

\paragraph{Formal verification.} Theorem~\ref{thm:cross} and part (a) of Corollary~\ref{cor:cases} are proved in Lean~4 with Mathlib. The proofs assume three known theorems as hypotheses: the structure theorem for graphs without a minor drawn with one crossing~\cite{onecrossing}, the bounded treewidth for a planar excluded minor~\cite{rs}, and the labels of $O(\log n)$ bits for properties in monadic second-order logic on graphs of bounded treewidth~\cite{meta}. The other theorems are proved only on paper. Section~\ref{sec:lean} describes the scope.

\section{Plane graphs, trees and records}\label{sec:basics}

We recall from~\cite{first} how a vertex can check a connected plane graph whose edges may be missing in $G$. This uses the scheme for planar graphs of~\cite{planar} in a form with Euler's formula. Let $T$ be a connected graph with at least two vertices, which are vertices of $G$. It has a name $D$, which is also the identifier of a vertex of $T$, and this vertex is denoted by $\id(D)$. The \emph{data of an edge} $ab$ of $T$ consist of the name $D$ and the following numbers.
\begin{itemize}
\item For each end $a$, its degree $d(a)$ in $T$, its distance from $\id(D)$ in a spanning tree of $T$ with root $\id(D)$, and its parent in this tree (none for the root).
\item If $T$ has a fixed plane embedding, with the faces as its boundary walks, then for each of the two half-edges $a\to b$ and $b\to a$ its number $0,\dots,d-1$ in the cyclic order around its tail, the name of the face that it follows, and its distance along the boundary of this face to the \emph{leader} of the face. The leader is one half-edge on the boundary of the face, and the face is named by it, as an ordered pair of identifiers. After the half-edge $u\to a$, the face continues with the half-edge at $a$ that follows $a\to u$ in the cyclic order. We say that these two half-edges form a \emph{corner} of the face at $a$.
\item In this case also, for each end $a$, the sum $\sigma(a)$ of $2-d(x)+2\ell(x)$ over all $x$ in the subtree of $a$, where $\ell(x)$ is the number of leaders with tail $x$. At the root this is $2(n_T-m_T+f_T)$, for the numbers of vertices, edges and faces of $T$.
\end{itemize}

If $ab$ is an edge of $G$, its data are stored at one of its ends. If not, it is represented by a path of $G$ from $a$ to $b$, and the vertices on the path store a \emph{record}: the name of $D$, the ends $a$ and $b$, the data of the edge $ab$, the distances from the vertex to $a$ and to $b$ along the path, and the previous and the next vertex. So an end of $ab$ sees the data of this edge in any case. An edge $va$ \emph{occurs at $v$ for $D$} if its data are stored for the edge $va$ of $G$ at $v$ or $a$, or if $v$ sees a record for $(D,v,a)$ that is next to the end $v$.

All this takes $O(\log n)$ bits for each edge that is stored and for each record. We use the following two checks of a vertex $v$ of $T$.
\begin{enumerate}[label=(T\arabic*)]
\item\label{c4} \emph{Tree.} The distance of $v$ is $0$ if and only if $v=\id(D)$, and then $v$ has no parent. Otherwise the parent of $v$ in the tree is the other end of an edge that occurs at $v$ for $D$, and its distance is smaller by one.
\item\label{c6} \emph{Embedding.} The number $d(v)$ is the number of edges that occur at $v$ for $D$, and their numbers are $0,\dots,d(v)-1$. For every half-edge that enters $v$, the next half-edge of the face has the same face name, and if the distance of the first one is not $0$, the distance of the next one is smaller by one. A half-edge has distance $0$ if and only if it is the one that names its face. The sum $\sigma(v)$ is $2-d(v)+2\ell(v)$ plus the sums of the children of $v$, which are the other ends of edges that occur at $v$ for $D$ and have $v$ as their parent, and $\sigma(v)=4$ if $v=\id(D)$.
\end{enumerate}

If \ref{c4} holds at all vertices, the distances decrease along the parents until they are $0$, so the parents form a spanning tree with root $\id(D)$, and $T$ is connected. If \ref{c6} holds as well, the cyclic orders define an embedding of $T$ in an orientable surface. Along each face the distances decrease by one until they are $0$, which happens only at the half-edge that names the face, so each face has exactly one leader. The sums are added along the spanning tree, so $2(n_T-m_T+f_T)=4$, and by Euler's formula the embedding is plane.

\section{Double claws and walls}\label{sec:further}

Let $D$ be a graph and $A=\{a,b,c\}\subseteq V(D)$. A \emph{double claw} at $A$ in $D$ consists of disjoint connected sets $U,V,B_a,B_b,B_c$ of vertices with $a\in B_a$, $b\in B_b$, $c\in B_c$, such that each of $U$ and $V$ has a neighbour in each of $B_a,B_b,B_c$. In this section we show that a side of a separator with three vertices contains a double claw if it is not flat, and that a planar torso of large treewidth contains every planar graph in a disc in a prescribed position.

\begin{lemma}\label{lem:claw}
Let $G$ be a $3$-connected nonplanar graph and $z$ a vertex of degree $3$ with the neighbours $a,b,c$. Then $G-z$ has a double claw at $\{a,b,c\}$.
\end{lemma}

\begin{proof}
$G$ is not $K_5$, as $z$ has degree $3$. So $G$ contains a subdivision $K$ of $K_{3,3}$, by Wagner's theorem~\cite{wagner}. The \emph{branch vertices} of $K$ are $x_1,x_2,x_3$ and $y_1,y_2,y_3$, and the \emph{branch paths} connect each $x_i$ with each $y_j$.

(1) \emph{If three vertices $r_1,r_2,r_3$ of $K$ are not all on one branch path, then $K$ has a double claw at them. If two of them are on one branch path $L$, one exists that contains no edge and no inner vertex of the part of $L$ between these two.} Contract parts of branch paths such that the three vertices become three different branch vertices. This is possible: a vertex inside a branch path can be moved to either end of it. If two of them are on one branch path, they are moved to its two ends, and the third is on another path and has an end outside these two. If no two are on one branch path, all three are branch vertices of one side or inner vertices of different paths or a mixture, and different ends can be chosen, since $K_{3,3}$ has no triangle. It remains to find a double claw for three branch vertices in $K_{3,3}$. For $x_1,x_2,x_3$ take $U=\{y_1\}$, $V=\{y_2\}$. For $y_1,y_2,x_1$ take $U=\{x_2\}$, $V=\{x_3\}$ and the sets $\{y_1\}$, $\{y_2\}$, $\{x_1,y_3\}$. The edges $x_1y_1$ and $x_1y_2$ are not used. The other cases are symmetric.

(2) \emph{Suppose that $z\notin K$ for some choice of $K$.} By Menger's theorem there are three paths $F_1,F_2,F_3$ from $z$ to $K$ that share only $z$ and end in different vertices $r_1,r_2,r_3$ of $K$. They use all three edges at $z$. If the ends are not on one branch path, (1) gives the claim. Otherwise let $L$ be this branch path, with ends $x$ and $y$, and let the order on $L$ be $x,r_1,r_2,r_3,y$. Choose $K$ and the paths $F_k$ among all such choices such that the part of $L$ outside the segment from $r_1$ to $r_3$ has as few edges as possible. The set $I$ of all vertices of the $F_k$ and of the segment between $r_1$ and $r_3$, without $r_1$ and $r_3$, is connected. Since $\{r_1,r_3\}$ does not separate $G$, there is a path $\Lambda$ from a vertex $j\in I$ to a vertex $i$ of $K$ outside the segment from $r_1$ to $r_3$, without further vertices in $K$ or the $F_k$. Here $j\ne z$, because all edges at $z$ are used.
\begin{itemize}
\item Let $i\notin L$. If $j$ is inside $L$, then $r_2$ can be moved along $L$ to $j$ and then along $\Lambda$ to $i$. If $j$ is on $F_k$, then $F_k$ up to $j$ together with $\Lambda$ is a path from $z$ to $i$. In both cases $z$ has three paths that end in $i$ and in two vertices of $L$. By (1) there is a double claw at these three vertices that does not use the part of $L$ between the last two, so it is disjoint from the three paths up to their ends. Each path is added to the set of its end, without $z$.
\item Let $i\in L$, and by symmetry let $i$ be between $x$ and $r_1$, $i\ne r_1$. If $j$ is on $L$, replace the segment of $L$ from $i$ to $j$ by $\Lambda$. Then $r_1$ is connected to $i$ along the old segment. If $r_2$ is on the old segment, it is connected to $j$ along it. So $z$ has paths to $i$, to $r_2$ or $j$, and to $r_3$ on the new branch path. If $j$ is on $F_1$ or $F_2$, the path $F_k$ up to $j$ together with $\Lambda$ leads from $z$ to $i$, and $i$, $r_3$ and the remaining end are on $L$. If $j$ is on $F_3$, replace the segment of $L$ from $i$ to $r_3$ by $\Lambda$ and the part of $F_3$ from $j$ to $r_3$. Then $z$ has the path to $j$ on $F_3$, the path $F_1$ continued along the old segment to $i$, and $F_2$ continued along the old segment to $r_3$. In all cases the part of the branch path outside the new segment has fewer edges, a contradiction.
\end{itemize}

(3) \emph{Suppose that $z\in K$.} If $z$ is a branch vertex of $K$, say $z=x_3$, let $U$ and $V$ be the sets $\{x_1\}$ and $\{x_2\}$ together with the inner vertices of their branch paths to $y_1$, $y_2$ and $y_3$, and let each of the other three sets consist of $y_j$ and the vertices of the branch path from $z$ to $y_j$ without $z$. So let $z$ be inside a branch path $L$ with ends $x$ and $y$. The third edge at $z$ starts a path $F$ from $z$ to another vertex $r$ of $K$, without further vertices in $K$, as $G-z$ is connected. If $r\notin L$, then $L$ leads from $z$ to $x$ and to $y$, and $F$ leads to $r$, and (1) gives a double claw without the part of $L$ between $x$ and $y$. So let $r\in L$, by symmetry between $z$ and $y$. Choose $K$ and $F$ such that the segment from $r$ to $y$ has as few edges as possible. Between $z$ and $r$ there are two paths, $F$ and a segment of $L$, and not both are a single edge. Since $\{z,r\}$ does not separate $G$, there is a path $\Lambda$ from an inner vertex $j$ of one of them to a vertex $i$ of $K$ outside them, without further vertices in $K$ or $F$. By exchanging the two paths let $j$ be on $F$. If $i\notin L$, the path $F$ up to $j$ and then $\Lambda$ leads from $z$ to $i\notin L$, and this case is done. If $i$ is between $r$ and $y$, this path leads from $z$ to $i$, a contradiction to the choice. If $i$ is between $x$ and $z$, $i\ne z$, replace the segment of $L$ from $i$ to $r$ by $\Lambda$ and the part of $F$ from $j$ to $r$. The new subdivision does not contain $z$, and (2) applies.
\end{proof}

\begin{lemma}\label{lem:side}
Let $G$ be a $3$-connected graph, $A=\{a,b,c\}\subseteq V(G)$, and $K$ a component of $G-A$ with $K\cup A\ne V(G)$. Let $D$ be $G[K\cup A]$ without the edges inside $A$, and let $D^+$ be $D$ with a new vertex $z$ joined to $a,b,c$. If $D^+$ is not planar, then $D$ has a double claw at $A$.
\end{lemma}

\begin{proof}
By induction on $\abs K$. Every component of $G-A$ has all of $a,b,c$ as neighbours, as $G$ is $3$-connected. Suppose first that $a$ has only one neighbour $a'$ in $K$, and let $A'=\{a',b,c\}$. If $K=\{a'\}$, then $D^+$ is planar. So each component of $K-a'$ has the neighbours $a',b,c$. If there are at least two, take them as $U$ and $V$, with the sets $\{a,a'\}$, $\{b\}$, $\{c\}$. If there is one, $K'=K-a'$, it is a component of $G-A'$. The graph $D'^+$ for $A'$ and $K'$ is not planar: otherwise the edges $a'b$ and $a'c$ could be added to it next to the edges at $z$, and after subdividing $za'$ this contains $D^+$. By induction there is a double claw at $A'$, and $a$ is added to the set of $a'$.

Now let each vertex of $A$ have at least two neighbours in $K$. We show that $D^+$ is $3$-connected. Then Lemma~\ref{lem:claw} gives the claim. Suppose that at most two vertices separate $D^+$. If $z$ is not one of them, a part $S$ without $z$ has no vertex of $A$, so $S\subseteq K$, and the two vertices separate $S$ in $G$, a contradiction. So let $z$ and $t$ separate $D^+$. Each component of $D-t$ contains a vertex of $A$, since otherwise $t$ separates it in $G$. So there is a component $S$ with exactly one vertex of $A$, say $a$. Since $a$ has a neighbour in $K-t$, $S-a$ is not empty, and $\{a,t\}$ separates $S-a$ in $G$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:wall}
Let $Q$ be a graph with three vertices, its \emph{roots}, that can be drawn in a disc with the roots on the boundary. There is a number $t(Q)$ with the following property. Let $T$ be a $3$-connected planar graph of treewidth larger than $t(Q)$, let $\mathcal A$ be a set of triangles that are boundaries of faces of $T$, and let $A\in\mathcal A$. Let $J$ be obtained from $T$ by deleting all edges inside the triangles in $\mathcal A$ and adding, for each $A'\in\mathcal A$ with $A'\ne A$, a new vertex $w_{A'}$ that is joined to the three vertices of $A'$. Then, for each bijection from the roots to $A$, $Q$ is a minor of $J$ such that the branch set of each root contains the vertex of $A$ that is assigned to it.
\end{lemma}

\begin{proof}
The graph $J$ is planar, since $w_{A'}$ can be drawn in the face $A'$ of $T$, and $A$ is on a common face $f$ of $J$. The treewidth of $J$ is large if that of $T$ is large: from a tree decomposition of $J$ of width $s$ one gets one of $T$ of width at most $3s+4$, by replacing $w_{A'}$ by $A'$ in every bag and adding two vertices of $A$ to all bags. So $J$ contains a large wall as a subgraph~\cite{rs}. The face $f$ is in one face of this wall. So there is a large part $W$ of the wall, with three nested cycles $C_1,C_2,C_3$ and a large wall $W'$ inside $C_3$, such that $A$ is outside $C_1$ or on $C_1$.

\emph{There are three disjoint paths in $J$ from $A$ to any three given vertices on the boundary of $W'$ with degree $3$ in $W$, and they meet $W'$ only in these vertices}, if the given vertices are connected to $C_1$ by three disjoint paths in $W$ that cross $C_3,C_2,C_1$ and meet $W'$ only at their ends. Since $T$ is $3$-connected, it has three disjoint paths from $A$ to vertices of $T$ in $W'$. There are at least three such vertices, since no two of the vertices $w_{A'}$ are adjacent. The paths can be chosen such that each has only its first vertex in $A$, so they use no edge inside $A$, and such that no path contains two vertices of a triangle $A'\in\mathcal A$ that are not consecutive on it. Then at most one of the paths uses an edge inside $A'$, and only one such edge, which can be replaced by a path through $w_{A'}$. So there are three disjoint paths in $J$ from $A$ to $W'$, each of which is stopped at its first vertex in $W'$, possibly some $w_{A'}$. Each of them meets $C_1$, $C_2$ and $C_3$. Let $R_1,R_2,R_3$ be their parts up to the first vertex on $C_3$. They do not enter the inside of $C_3$. Consider the union of $R_1,R_2,R_3$, $C_1,C_2,C_3$ and the three paths in $W$. After the removal of two vertices at least one of the paths $R_k$, one of the cycles and one of the paths in $W$ is left, and they are connected. So by Menger's theorem the union contains the three disjoint paths.

Since $Q$ can be drawn in a disc with the roots on the boundary, it is a minor of a large enough wall $W'$, such that the sets of the roots contain three given vertices on the boundary of $W'$ that are far from each other. To see this, draw $Q$ in a disc inside $W'$ and connect the roots by disjoint curves with the three given vertices. The result is a planar graph in a disc with three vertices on the boundary, and it is a minor of a fine enough wall. The three vertices can be chosen such that they have the disjoint paths to $C_1$ in $W$ that are needed above. Their cyclic order does not matter, since $Q$ can be reflected. Together with the three paths this gives the claim.
\end{proof}

\section{Excluded minors drawn with one crossing}\label{sec:cross}

Let $H$ be as in Theorem~\ref{thm:cross}. For planar $H$ the theorem is contained in~\cite{rs,meta}. So let $H$ be nonplanar. The torsos of the decomposition are treated as in Section~\ref{sec:basics}. The difficulty is that only one part may be glued at a set of three vertices, so that all path requests at this set go to this part. The proof uses that in a $3$-connected graph two separators of three vertices are connected in a restricted way (Lemma~\ref{lem:sides}).

\subsection{The decomposition}

By a theorem of Robertson and Seymour~\cite{onecrossing}, for every minor $H'$ of a graph drawn with one crossing there is a number $t(H')$ such that every $H'$-minor-free graph has a tree decomposition in which adjacent bags share at most three vertices and every torso is planar or has treewidth at most $t(H')$. The \emph{torso} of a bag is the graph induced by the bag together with all edges inside the sets shared with adjacent bags.

\begin{lemma}\label{lem:triangle}
Let $B$ be a $3$-connected graph, $A$ a set of three vertices, and $K$ a component of $B-A$ with $\abs K\ge2$. Then $B[K\cup A]$ has three disjoint connected sets, each with one vertex of $A$, that are pairwise adjacent by edges that do not lie inside $A$.
\end{lemma}

\begin{proof}
Let $J$ be $B[K\cup A]$ without the edges inside $A$. If $J$ contains a cycle $Q$, there are three disjoint paths from $A$ to $Q$ in $J$, since at most two vertices that separate $A$ from $Q$ in $J$ would separate vertices in $B$. The paths and $Q$ give the sets. Otherwise $J$ is a forest. It is a tree, since $K$ is connected and every vertex of $A$ has a neighbour in $K$. The vertices of $K$ have degree at least $3$ in $J$, so all leaves are in $A$. A tree with at most three leaves has at most one vertex of degree at least $3$, so $\abs K=1$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:crossdec}
There is a number $t$ depending on $H$ such that the following holds for every $3$-connected $H$-minor-free graph $B$ and every edge $uv$ of $B$. There is a rooted tree of pieces $D$ with sets $N_D\ne\emptyset$ that partition $V(B)$, sets $A_D$ and graphs $T_D$ on $N_D\cup A_D$ with the following properties. Here $C_D$ is the union of the sets $N_E$ over $D$ and its descendants.
\begin{enumerate}[label=(\alph*)]
\item The root contains $u$ and $v$. For the root $A_D=\emptyset$. For every other $D$, $\abs{A_D}=3$, $C_D$ is connected, $A_D$ is the set of neighbours of $C_D$, $A_D\subseteq N_P\cup A_P$ and $A_D\cap N_P\ne\emptyset$ for the parent $P$, and at least two vertices are not in $C_D\cup A_D$.
\item $T_D$ consists of $B[N_D\cup A_D]$ and all edges inside $A_D$ and inside $A_E$ for the children $E$ of $D$. It is a minor of $B$, and it is planar or has treewidth at most $t$.
\end{enumerate}
\end{lemma}

We call $T_D$ the \emph{torso} and $A_D$ the \emph{adhesion set} of $D$.

\begin{proof}
Let $H$ be a minor of the graph $H_0$, which is drawn with one crossing, of the edges $e$ and $f$. They have no common end, since otherwise $H_0$ and $H$ are planar. Let $H^+$ be obtained from $H_0$ by replacing every edge except $e$ and $f$ by two paths of length two with the same ends. Then $H^+$ can be drawn with one crossing, $H_0$ is a minor of $H^+$, and this remains true if one edge of $H^+$ other than $e$ and $f$ is deleted. Let $t=\max(t(H^+),3)$.

For a component $K$ of $B-A$ with $\abs A=3$ and $A$ the set of neighbours of $K$, let $B_K$ be $B[K\cup A]$ with all edges inside $A$. It is $3$-connected. \emph{$B_K$ is $H^+$-minor-free.} If at least two vertices of $B$ are not in $K\cup A$, then $B_K$ is a minor of $B$, by Lemma~\ref{lem:triangle} or because two further components can be contracted into two vertices of $A$. As $H$ is a minor of $H^+$, $B_K$ has no $H^+$ minor. If there is only one such vertex $o$, it is adjacent to all of $A$. Suppose $B_K$ has an $H^+$ minor. Then at least one edge inside $A$ is not needed for an $H_0$ minor: if two of the three edges are inside one branch set, the third is not needed. If exactly one is inside a branch set, the other two join the same two branch sets, and one is not needed. If all three join different branch sets and are needed, they form a triangle of $H^+$. As $e$ and $f$ have no common end, this triangle contains an edge other than $e$ and $f$, and $H_0$ is still a minor without it. Let $bc$ be this edge and $a$ the third vertex of $A$. Contracting $oa$ in $B$ gives the other two edges, so $H_0$ and $H$ are minors of $B$, a contradiction.

Now let $K$ and $A$ be as above. We define a piece $D$ with $A_D=A$ and $C_D=K$. Take the tree decomposition of $B_K$ for $H^+$ with the smallest number of bags. The clique $A$ is in a bag $Z$. If $\abs Z\le3$, then $Z=A$, and as $K$ is connected, $K$ has all its neighbours $A$ in one set shared with an adjacent bag, so $Z$ could be omitted. So $\abs Z\ge4$. For a set $Z$ with $A\subseteq Z\subseteq K\cup A$ let $T_Z$ be $B_K[Z]$ with all edges between neighbours of $K'$ added, for every component $K'$ of $B_K-Z$. For a bag $Z$ each such set of neighbours is in a shared set, so it has exactly three vertices, and $T_Z$ is a subgraph of the torso. So there are sets $Z$ with $A\subseteq Z$ and $\abs Z\ge4$ for which $T_Z$ is planar or has treewidth at most $t$ and every component $K'$ has three neighbours. Let $Z$ be a smallest one. \emph{$T_Z$ has no triangle $A'$ such that $T_Z-A'$ is not connected}: otherwise the clique $A$ is in $A'\cup X$ for a component $X$ of $T_Z-A'$, and $A'\cup X$ is a smaller set with the same properties. A component $K'$ of $B_K-Z$ does not have the neighbourhood $A$, since otherwise $K'=K$.

If a component $K'$ consists of one vertex $w$ and no other component has the same neighbourhood $A'$, we add $w$ to $Z$ and do not add the edges inside $A'$ on behalf of $K'$. If $T_Z$ is planar, the triangle $A'$ is the boundary of a face, and $w$ can be drawn in it, so the graph stays planar. The treewidth stays at most $t$, as $t\ge3$. Let $N_D$ be the resulting set without $A$. The remaining components $K'$ with their neighbourhoods give the children. Then (b) holds: the edges inside $A_E$ for a child $E$ are obtained by contractions in $C_E$ by Lemma~\ref{lem:triangle}, or from two components with the same neighbourhood. The edges inside $A$ are obtained in the same way from the at least two vertices outside $K\cup A$.

For the root take $B$ itself and the edge $uv$ in place of $B_K$ and $A$, and proceed in the same way. Again there is a bag $Z$ with $\abs Z\ge4$: if $\abs Z\le3$, every component of $B-Z$ has all of $Z$ as neighbours, as $B$ is $3$-connected, and $Z$ could be omitted. Each child has at least two vertices outside $C_E\cup A_E$, unless the root is $Z=A'\cup\{o\}$ and $B-Z$ has only one component $K'$, with the neighbourhood $A'$. In this case let $Z'$ be the set found above for $K'$ and $A'$, and use $Z'\cup\{o\}$ as the root, without the edges inside $A'$ that are not in $B$. Again $A'$ is the boundary of a face if $T_{Z'}$ is planar. The root then has at least five vertices. For a child $E$ of another piece $D$ the set $N_D\cup A_D$ has at least four vertices, and at least one vertex outside $C_D\cup A_D$ exists, so the condition holds. The sets $C_D$ become smaller, so the construction ends.
\end{proof}

\subsection{Two separators of three vertices}

Let $D$ be a piece of Lemma~\ref{lem:crossdec}, not the root, $E$ a child of $D$, and let $W(D,E)$ be $B[(C_D\cup A_D)\setminus C_E]$ without the edges inside $A_D$.

\begin{lemma}\label{lem:sides}
Every component of $W(D,E)$ contains as many vertices of $A_D$ as of $A_E$, and at least one. If it contains only one vertex $a$ of $A_D$ and only one vertex $p$ of $A_E$, then it consists of the vertex $a=p$ or of the edge $ap$.
\end{lemma}

\begin{proof}
Suppose at most two vertices separate $A_D$ from $A_E$ in $W(D,E)$. Then they separate $C_E$ from the vertices outside $C_D\cup A_D$ in $B$, which is impossible. So there are three disjoint paths from $A_D$ to $A_E$ in $W(D,E)$, and they contain all vertices of both sets. A component that contains $k$ of the paths contains $k$ vertices of each set. If $k=0$, the component has no neighbours in $B$ outside itself, which is impossible. If $k=1$, all neighbours of the component without $a$ and $p$ are among $a$ and $p$, so it has no further vertices.
\end{proof}

A vertex $a\in A_D$ is \emph{single for $E$} if $\{a\}$ is a component of $W(D,E)$. Then $a\in A_E$, and all neighbours of $a$ in $C_D$ are in $C_E$.

\begin{lemma}\label{lem:types}
The pieces can be chosen such that each $D$ except the root is of one of the following two types.
\begin{itemize}
\item \emph{Step:} $N_D=\{p\}$, $D$ has one child $E$, $A_D=\{a,b,c\}$, $A_E=\{p,b,c\}$, and $a$ is the only neighbour of $p$ in $A_D$.
\item \emph{Plain:} for every child $E$, each component of $W(D,E)$ with one vertex of $A_D$ is a single vertex.
\end{itemize}
At most three pieces of the first type follow each other.
\end{lemma}

\begin{proof}
Suppose $\{a,p\}$ is a component of $W(D,E)$ with the edge $ap$, $a\in A_D$ and $p\in A_E\cap N_D$. Then $p$ has no neighbours in $B$ outside $C_E$ except $a$, and $p$ is in no $A_{E'}$ for another child $E'$. If $N_D=\{p\}$, then there is no other child, since its adhesion set contains $p$, and $A_E$ consists of $p$ and the two other vertices of $A_D$. So $D$ is a step. If $\abs{N_D}\ge2$, replace $D$ by a step $D_1$ with $N=\{p\}$ and $A=A_D=\{a,b,c\}$, and its child $D_2$ with $N=N_D\setminus\{p\}$ and $A=\{p,b,c\}$, which gets all children of $D$. The new set $C_D\setminus\{p\}$ is connected, since a component without $C_E$ would have its neighbours in $\{b,c\}$. The torso of $D_1$ is $K_4$. The torso of $D_2$ is obtained from $T_D$ by contracting $ap$, since $p$ is the only neighbour of $a$ in $N_D$. No child $E'$ of $D$ has $A_{E'}=\{p,b,c\}$, since then $C_{E'}$ would be the connected set $C_D\setminus\{p\}$. So (a) and (b) of Lemma~\ref{lem:crossdec} still hold. The number of pieces grows, so this ends.

Let $D$ be a step as above and let the next piece $E$ be a step with the new vertex $p'$. If $p$ is the vertex of $A_E$ that is adjacent to $p'$, then $p$ has only the neighbours $a$ and $p'$ in $B$, a contradiction. So each step replaces a vertex of $A$ that was not new in the steps directly before it.
\end{proof}

\begin{lemma}\label{lem:walks}
Let $D$ be plain and $x,y\in A_D$ different. There are two walks from $x$ to $y$ in $B[C_D\cup A_D]$ without edges inside $A_D$ such that a child $E$ of $D$ is visited by both of them only if $x$ or $y$ is single for $E$. If $x$ is single for $E$, both walks begin in $C_E$ and leave $C_E\cup\{x\}$ through different vertices of $A_E$ and do not return to $C_E$, and the same holds for $y$ from the other end.
\end{lemma}

\begin{proof}
A vertex $x$ is single for at most one child, which is called $E_x$ if it exists. If $x$ and $y$ were single for the same $E$, the third component in Lemma~\ref{lem:sides} would be a single vertex as well, and $A_E=A_D$, a contradiction. Let $X$ be the graph on $N_D\cup A_D$ with the edges of $B$ that are not inside $A_D$ and with a new vertex $w_E$ for every child $E$, adjacent to $A_E$. If $E_x$ exists, delete $w_{E_x}$ and join $x$ to the two vertices of $A_{E_x}\setminus\{x\}$ instead, and do the same for $y$. Each $w_E$ and each of these new edges can be used once, and everything else can be used any number of times. We show that no single $w_E$ or new edge separates $x$ from $y$. Then there are two walks by Menger's theorem. If $w_E$ is in $X$, neither $x$ nor $y$ is single for $E$. By Lemma~\ref{lem:sides}, as $D$ is plain, a component of $W(D,E)$ that does not contain all of $A_D$ comes with a component that is a single vertex of $A_D$, and $x$ and $y$ are in the same component. A walk in this component gives one in $X$, where the part up to the last visit of $C_{E_x}$ is replaced by one of the new edges, and in the same way for $y$. For a new edge at $x$, let $q$ be the end of the other new edge at $x$. By Lemma~\ref{lem:sides} the component of $W(D,E_x)$ that contains $q$ contains all of $A_D$ except $x$, so it contains $y$, and again there is a walk from $q$ to $y$.
\end{proof}

\subsection{Paths with a bounded load}\label{sec:crossload}

Let $G$ be a connected $H$-minor-free graph. Take the block tree of $G$ and the tree of $3$-connected components of each block, and choose a root. The \emph{parts} are a vertex, an edge, a cycle, or a $3$-connected minor $B$ of $G$. Each part has an adhesion set of at most two vertices, and if a pair is not an edge of $G$ and only one part is attached at it, this part and its parent are not both cycles. Replace each $3$-connected part $B$ by the pieces of Lemmas~\ref{lem:crossdec} and~\ref{lem:types}, where $uv$ is the adhesion pair of $B$ or an edge at its adhesion vertex. The root piece of $B$ gets the adhesion set of $B$ as $A_D$, and these vertices are removed from $N_D$. A part that is attached at a pair or a vertex is a child of the highest piece that contains it. Now all pieces form one tree. The \emph{home} of a vertex $v$ is the piece $D$ with $v\in N_D$. We have $N_D\ne\emptyset$, $T_D[N_D]$ is connected, $A_E\cap N_D\ne\emptyset$ for every child $E$ of $D$, $A_E$ is a clique in $T_D$, and each edge inside $N_D$ in $T_D$ is an edge of $G$ or is inside $A_E$ for some child $E$ of $D$. Each $T_D$ is $H$-minor-free and is planar or has treewidth at most $t$.

A \emph{request} to a piece $E$ is a pair $x,y\in A_E$, for which a path from $x$ to $y$ with all inner vertices in $C_E\cup A_E$ is wanted. There are two kinds of requests that do not come from other requests:
\begin{itemize}
\item for each edge $pq$ of $T_D[N_D]$ that is not in $G$, one request $pq$ to a child $E$ of $D$ with $p,q\in A_E$,
\item for each child $E$ of $D$ and each $p\in A_E\cap N_D$, choose a neighbour $y$ of $p$ in $T_E$ with $y\in N_E$. This is the \emph{link} of $p$ and $E$. If $py$ is not in $G$, there is one request $py$ to a child of $E$.
\end{itemize}
So each piece gets at most six such requests from its parent, three of them for links.

In the answer to a request, an inner vertex $v$ of the path is \emph{active} if the path uses it on behalf of a request to its home or, in part (2) of the next proof, to its part. Each edge that a request to $D$ uses without passing it on to a child has an end in $N_D$, as edges inside $A_D$ are not used. So each edge of the path has an active end, and this remains true if closed parts of a walk are removed.

\begin{lemma}\label{lem:crossload}
All requests can be answered such that each vertex is active on $O(1)$ paths.
\end{lemma}

\begin{proof}
A vertex is active at most once for each request to its home. So it suffices that each piece gets $O(1)$ requests.

(1) \emph{Inside one $3$-connected part $B$, without requests from outside $B$.} Here all edges of $B$ are treated as edges of $G$. For a piece $D$ of $B$ let $r_{xy}$ be the number of requests to $D$ for $xy$, and $L(D)$ their sum. A step $D$ passes each request on to its child, with $a$ replaced by $p$. If $D$ is plain, half of the requests for each pair $xy$ use the first walk of Lemma~\ref{lem:walks} and half the second. Let $E$ be a child of a plain $D$, and let $c_1,c_2,\dots$ be absolute constants.
\begin{itemize}
\item If no vertex of $A_D$ is single for $E$, then $L(E)\le L(D)/2+c_1$, because only one of the two walks for each pair visits $E$.
\item If $a$ is single for $E$, let $A_D=\{a,b,c\}$, $A_E=\{a,p,q\}$, $S=r_{ab}+r_{ac}$ and $r=r_{bc}$. The requests at $a$ go to $E$, half of them as $ap$ and half as $aq$. Of the requests $bc$ at most half visit $E$, as $pq$, because in $X$ the vertex $a$ is not on a path from $b$ to $c$. So $E$ gets at most $S/2+c_1$ requests for each of $ap$ and $aq$ and at most $r/2+c_1$ for $pq$. New requests at $a$ are added only if $E$ or its parent is a child of the home of $a$. So on the way down $S$ grows by at most $c_2$ in total while $a$ is in the adhesion sets and is single.
\end{itemize}

A step can replace $a$ by a new vertex $a'$. Then $a'$ takes the role of $a$, and $S$ stays the same up to $c_2$. This happens at most once as long as the vertex in this role is single at the plain pieces. To see this, note that $a$ is the only neighbour of $a'$ outside the next set $C$, so $a'$ has at least two neighbours in $C$. They stay in the next set $C$ while $a'$ is single, and also in a step that replaces another vertex $b$ by $p$, because $b$ is the only neighbour of $p$ in the adhesion set. But a step can replace $a'$ only if $a'$ has exactly one neighbour in its set $C$.

Let $D_0,D_1,\dots,D_m$ with $m\ge1$ be plain pieces, each followed by the next one up to at most three steps in between, such that the same vertex $a$ is single at each of $D_0,\dots,D_{m-1}$ for the next piece, where a vertex that replaces $a$ in a step counts as $a$. Let $m$ be as large as possible on a given path down the tree. Let $S$ and $r$ be the values at $D_0$. Then $L(D_i)\le S+r+c_3$ for all $i$, and at $D_m$ there are at most $S/2+c_3$ requests for each of $ap$ and $aq$ and at most $r/2+c_3$ for $pq$. Let $\Phi=S+3r/4$, so $L(D_i)\le4\Phi/3+c_3$. If another vertex is single at $D_m$ for the next piece, say $p$, then the new values are $S'\le S/2+r/2+2c_3$ and $r'\le S/2+c_3$. So
\[
\Phi'\le\tfrac78S+\tfrac12r+3c_3\le\tfrac78\Phi+3c_3.
\]
If no vertex is single at $D_m$ for the next piece $E$, then $L(E)\le2\Phi/3+c_4$. If the path ends, all its pieces have the bound $4\Phi/3+c_3$. Steps that replace other vertices change their names, but not the numbers, up to $O(1)$. As $\Phi\le L$ at the start of each such sequence, and $L$ is halved up to $c_1$ where no vertex is single, all $L(D)$ are bounded by an absolute constant. So each edge of $B$ is used by at most $M$ requests, for an absolute constant $M$, including the requests that belong to the edge itself.

(2) \emph{All parts.} If several parts are attached at the same pair, all requests at this pair are divided evenly between two of them. Let $R$ be the number of requests to a part with adhesion pair $uv$. If the part is a $3$-connected graph $B$, then $B$ without the edge $uv$ contains two paths from $u$ to $v$ without common inner vertices. Half of the $R$ requests use the first and half the second. So a part attached at a pair $xy$ of $B$ gets at most $R/2+M+1$ requests. Inner vertices of these paths are not $u$ or $v$. If the part is a cycle, a part attached at a pair of it gets at most $R+3$ requests, and at most $(R+4)/2$ if several parts are attached at this pair. A part that is attached at an edge of $G$ or that has at most one adhesion vertex gets no requests. So if one cycle follows another one, there are no requests or the number is halved, up to a constant. Hence all numbers are bounded. An edge $xy$ of $B$ that is not in $G$ is replaced by the path that the child at $xy$ gives, and each edge of this path has an active end. In total a vertex of $B$ is active for $O(1)$ requests of (1) and at most $R/2+1$ requests to $B$.
\end{proof}

\subsection{The labels}\label{sec:crosslabels}

The common data of a piece $D$ are its name $\id(D)\in N_D$, its depth, the name of its parent, the set $A_D$ in an order $a_1,a_2,a_3$, the set $M_D=A_D\cap N_P$ for the parent $P$ of $D$, and whether $D$ is \emph{narrow}, that is, not planar. Every vertex $v$ with home $D$ stores the name of the root piece, the common data of $D$, and the set $\alpha(v)\subseteq A_D$ of its neighbours in $T_D$ that are in $A_D$. If $v$ is the end $y$ of the link of $p$ and $D$, it stores this as well. The data of an edge of $T_D[N_D]$ are as in Section~\ref{sec:basics}, for the graph $T=T_D[N_D]$, and they also contain the common data of $D$. The same holds for the data and records of the links of a vertex $p$ and $D$. There are the following changes.
\begin{itemize}
\item For planar $D$, the set $A_D$ is a clique outside the connected graph $T_D[N_D]$. So in an embedding of $T_D$ it is in one face $\varphi$ of $T_D[N_D]$, and along the boundary walk of $\varphi$ the corners at which edges to the vertices of $A_D$ begin form at most three consecutive arcs, where neighbouring arcs can share a corner. Take a corner in which an arc begins, let $a_1$ be the vertex whose arc begins first in this corner, and let $a_2$ and $a_3$ follow in the order of the walk. Put $a_0=a_3$. The leader of $\varphi$ is the half-edge that enters this corner, which is the first corner. Every corner of $\varphi$ gets two numbers $i\le j$ from $\{0,1,2,3\}$, which are stored with the half-edge that enters it, such that the first number at the first corner is $0$, the second number at the last corner is $3$, and the second number of each corner is the first number of the next one. For each $a\in\alpha(v)$ there is a corner of $\varphi$ at $v$ with $a=a_k$ for some $k$ between its numbers. The name of $\varphi$ is part of the common data. For $\abs{A_D}=k<3$ the same is done with $a_0=a_k$ and the numbers $0,\dots,k$, where the last number is $k$. If $N_D$ has only one vertex, there are no edges and no such data.
\item The spanning tree of $T_D[N_D]$ also carries, for each $p\in M_D$, the number of links of $p$ and $D$ in each subtree.
\item The edges of $T_D[N_D]$ that are in $G$ are assigned such that each vertex gets at most $\max(t,5)$.
\end{itemize}

For each path of Lemma~\ref{lem:crossload} that belongs to an edge $pq$ or to a link, every active vertex holds a record as in Section~\ref{sec:basics}. If the next vertex on the path is not active, the record also contains the vertex after it, which is active, and the same holds for the previous vertex. A vertex that is not active stores nothing. It sees the records of its two neighbours on the path.

Let $G^*$ be the following graph with the vertex set $V(G)$. For narrow $D$ it contains $T_D[N_D]$, and for the other $D$ the spanning tree of $T_D[N_D]$. For each $D$ with $A_D\ne\emptyset$ it contains the link $py$ for the first vertex $p$ of $M_D$ in the order of $A_D$. So $G^*$ is connected, and each of its blocks has at most two vertices or is a subgraph of $T_D$ for a narrow $D$. So its treewidth is at most $t$. Its vertices have colours that say whether the home is narrow, how many vertices $A_D$ has, and which of $a_1,a_2,a_3$ are in $\alpha(v)$, and the edges are coloured as links, tree edges, and others. Consider the property that for each narrow $D$ the graph that consists of $T_D[N_D]$, the clique $A_D$ and the edges between $v$ and $\alpha(v)$ for $v\in N_D$ is $H$-minor-free. In $G^*$ with these colours it can be expressed in monadic second-order logic, since the sets $N_D$ are the components after the links are removed. The colours can be coded in an uncoloured graph with $O(n)$ vertices and the same bound for the treewidth, for example by numbers of pendant vertices, also at new vertices on the edges. So by~\cite{meta} there are labels of $O(\log n)$ bits with which the vertices of $G^*$ can check this property and the bound for the treewidth. These labels are part of the labels of the vertices, and for each edge of $G^*$ its data or the records of its path contain the labels of both ends and of the additional vertices that code the colour of the edge. The labels of the other additional vertices are stored at the vertex where they hang.

\paragraph{The local check.} The edges that occur at $v$ are defined as in Section~\ref{sec:basics}. Every vertex $v$ with home $D$ checks the following.
\begin{enumerate}[label=(D\arabic*)]
\item\label{d1} Each neighbour $u$ of $v$ in $G$ has home $D$, and then the edge $uv$ occurs at $v$ for $D$, or $u\in\alpha(v)$, or $v\in\alpha(u)$.
\item\label{d2} In each record the ends $a$ and $b$ are different, both distances are at least $1$, and the previous and the next vertex are neighbours of $v$. The previous vertex is $a$ if and only if the distance to $a$ is $1$, and the next vertex is $b$ if and only if the distance to $b$ is $1$. Consecutive records of a path have the same $D$, $a$ and $b$ and equal data, also if a vertex without a record is between them. The records at $v$ and at its neighbours fit together along each path: the distances to the two ends change by one from vertex to vertex, and a vertex without a record for a path that is between two neighbours with records for it is named by both of them in the right order.
\item\label{d3} Every edge that is not a link and occurs at $v$ occurs for the home $D$ of $v$. If there is no such edge, then $v=\id(D)$. All common data of $D$ at $v$ are equal, the data of $v$ are equal in all edges, edges that occur several times have equal data, and \ref{c4} holds for $T_D[N_D]$. All vertices of $\alpha(v)$ are in $A_D$, and $\abs{A_D}\le3$. If $v$ is the end $y$ of a link of $p$ and $D$, then $yp$ is an edge of $G$ or a record next to $v$ belongs to this link. The numbers of links are added correctly along the tree, and for $\id(D)$ the number is $1$ for each $p\in M_D$. If $A_D\ne\emptyset$, then $M_D\ne\emptyset$. All neighbours of $v$ have the same root name, and if $A_D=\emptyset$, it is $\id(D)$.
\item\label{d4} For each link of $v$ and a piece $E$, with $v\in M_E$, the parent of $E$ is $D$, the depth of $E$ is larger than that of $D$, $\abs{A_E}\le3$, and each other vertex $q$ of $A_E$ is in $M_E$, and the edge $vq$ occurs at $v$ for $D$, or $q\in\alpha(v)$.
\item\label{d5} If $D$ is planar and an edge that is not a link occurs at $v$, \ref{c6} holds for $T_D[N_D]$, and the numbers at the corners of $\varphi$ and the set $\alpha(v)$ are as above.
\item\label{d6} The check of~\cite{meta} for $G^*$ accepts.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:cross}]
Completeness holds by the construction. For the soundness let all vertices accept. By \ref{d2} every edge that occurs at one of its ends occurs at the other end with the same data. As in Section~\ref{sec:basics}, the vertices with home $D$ form a connected graph $T_D[N_D]$ with a spanning tree with root $\id(D)$, and they have the same common data. Let $T_D$ be this graph with the clique $A_D$ and the edges from $v$ to $\alpha(v)$. If $D$ is planar and $N_D$ has at least two vertices, $T_D[N_D]$ has an embedding in the plane, and by \ref{d5} the clique $A_D$ can be drawn in the face $\varphi$. So $T_D$ is planar. If $N_D$ has one vertex, $T_D$ has at most four vertices and is planar.

Let $A_D\ne\emptyset$. By \ref{d3} there is a link for each $p\in M_D$, and $M_D\ne\emptyset$. By \ref{d2} it leads from $y$ to $p$, so $p$ sees the common data of $D$. By \ref{d4} the home of $p$ is the parent $P$ of $D$, $P$ has a smaller depth, every vertex of $A_D$ is in $N_P\cup A_P$, and $A_D$ is a clique in $T_P$: two vertices of $A_P$ are adjacent in $T_P$, and every other pair contains a vertex $p\in M_D$ and is checked by it. It follows by induction that the homes of all vertices of $A_D$ have a smaller depth than $D$. So the torsos $T_D$ can be glued in the order of their depth along cliques of at most three vertices. There is only one piece without adhesion set, since $G$ is connected. So $G^*$ is defined by the labels and is connected, and by \ref{d6} each narrow $T_D$ is $H$-minor-free. The planar ones are as well, since $H$ is nonplanar. By \ref{d1} every edge of $G$ is in some $T_D$. So $G$ is a subgraph of a graph that is built by clique sums over at most three vertices from $H$-minor-free graphs. Since $H$ is $4$-connected, $G$ is $H$-minor-free.
\end{proof}

\section{One-sided excluded minors}\label{sec:one}

Let $H$ be as in Theorem~\ref{thm:one}. For planar $H$ the theorem is contained in~\cite{rs,meta}, so let $H$ be nonplanar. In Section~\ref{sec:cross} it was used only at the end that $H$ is $4$-connected. Then it suffices that all torsos are $H$-minor-free. Now an $H$ minor can be spread over several pieces. A side of a separator with a planar torso of large treewidth contains every flat part of $H$. So this side can be replaced by one fixed planar graph, and the rest of the graph is divided into regions of bounded treewidth, in which the property can be checked.

\subsection{One-sided graphs}

Let $\mathcal H$ be the set of graphs $H$ in Corollary~\ref{cor:cases}(b). We write $P+u+v$ for the graph $P$ with the two new vertices $u$ and $v$.

\begin{lemma}\label{lem:onesided}
\begin{enumerate}[(a)]
\item Every $3$-connected graph without a $K_{3,4}$ minor is one-sided.
\item The graphs in $\mathcal H$ have no $K_{3,4}$ minor. So they are one-sided if they are $3$-connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(X,S)$ and $(Y,S)$ not be flat. If $X$ consists of one component, Lemma~\ref{lem:side} gives a double claw at $S$ in $H[X\cup S]$. If $X$ contains two components, they give a double claw at $S$, as each of them has all of $S$ as neighbours. The same holds for $Y$. The two double claws together are a $K_{3,4}$ minor, where the sets with the vertices of $S$ are united.

(b) Suppose that $K_{3,4}$ is a minor of a graph in $\mathcal H$. Then it is a minor of $P+u+v$, where $P$ is planar with $x,y,z$ on a common face. So $P+u$ and $P+v$ are planar. Let $a,b,c$ be the vertices of degree $4$ of $K_{3,4}$, and $W_1,\dots,W_4$ the other ones, and use the same names for their branch sets. If $u$ is in no branch set or in some $W_i$, then $K_{3,4}$ without $W_i$ contains $K_{3,3}$, which is a minor of $P+v$, a contradiction. The same holds for $v$. So $u$ and $v$ are in branch sets of $a,b,c$. If they are in the same one, $v$ can be deleted, since it has the same neighbours as $u$, and $K_{3,4}$ is a minor of $P+u$, a contradiction. So let $u\in a$ and $v\in b$. Each of $a$ and $b$ contains one of $x,y,z$, since otherwise it consists of $u$ or $v$ only and has at most three neighbours. By symmetry let $b$ contain exactly one of them, say $x$, and let $y\in a$. If $z\in a$ or $z\in c$ or $z$ is in no branch set, then $v$ can be deleted: $b$ stays connected, and $v$ has no neighbour in any $W_i$. So $z\in W_i$ for some $i$, and $u$ and $v$ have neighbours in no other $W_j$. The sets $a\setminus\{u\}$ and $b\setminus\{v\}$ are connected, as each contains only one of $x,y,z$. So the sets $a\setminus\{u\}$, $b\setminus\{v\}$, $c$ and the three sets $W_j$ with $j\ne i$ give a $K_{3,3}$ minor of $P$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:glue}
Let $F_1$ and $F_2$ be graphs whose common vertices form a set $A$ with $\abs A=3$. Let $Q$ be a graph with three \emph{roots} that contains a triangle on its roots as a minor, where the branch sets contain the three roots, and such that, for each flat pair $(X,S)$ of $H$ and each bijection from $S$ to the roots, $H[X\cup S]$ with all edges inside $S$ is a minor of $Q$ in which the branch set of each $s\in S$ contains the root of $s$. If $H$ is a $3$-connected one-sided minor of $F_1\cup F_2$, then $H$ is a minor of $F_1$ or $F_2$ with a copy of $Q$ whose roots are identified with $A$.
\end{lemma}

\begin{proof}
Take a model of $H$ in $F_1\cup F_2$. Let $S$ be the set of vertices of $H$ whose branch sets meet $A$, so $\abs S\le3$, and let $X$ and $Y$ be the sets of the other vertices whose branch sets are in $F_1$ and in $F_2$. There are no edges between $X$ and $Y$. If $Y=\emptyset$, then $F_2$ is used only to connect vertices of $A$ or for edges between sets that meet $A$. The triangle on the roots of $Q$ serves the same purpose. The case $X=\emptyset$ is similar. Otherwise $S$ separates $X$ from $Y$, so $\abs S=3$, as $H$ is $3$-connected, and each branch set of $S$ contains exactly one vertex of $A$. As $H$ is one-sided, we may assume that $(Y,S)$ is flat. Then the parts of the model in $F_2$ can be replaced by the model of $H[Y\cup S]$ in $Q$.
\end{proof}

There is a planar graph $Q$ as in Lemma~\ref{lem:glue} that is drawn in a disc with the roots on the boundary, for example a part of a large enough wall: every flat pair can be drawn in a disc inside the wall, with disjoint curves to the three roots, and the order of the roots does not matter because of reflections. We fix such a $Q$.

\subsection{Large pieces and regions}\label{sec:regions}

Let $G$ be connected and $H$-minor-free. We use the parts and the pieces of Section~\ref{sec:crossload}. Lemmas~\ref{lem:triangle} to~\ref{lem:crossload} and their proofs use only that $H$ is a nonplanar minor of a graph drawn with one crossing. For a $3$-connected part $B$, all pieces of $B$ except the top one have adhesion sets of three vertices.

Let $t_1\ge t$ be a large number that depends on $H$. A piece $D$ is \emph{large} if $T_D$ is planar and has treewidth larger than $t_1$, and \emph{small} otherwise. Large pieces belong to $3$-connected parts.

\begin{lemma}\label{lem:faces}
Let $D$ be a large piece of $B$. Then $T_D$ is $3$-connected, and $A_D$, if $\abs{A_D}=3$, and $A_E$ for each child $E$ of $D$ with $\abs{A_E}=3$ are boundaries of faces of $T_D$. Let $A$ be one of these sets, and let $F$ be the graph $B$ without the edges inside $A$ and without the components of $B-A$ that do not contain vertices of $N_D\cup A_D$. Then $F$ contains $Q$ as a minor such that the branch sets of the roots contain the vertices of $A$, in every order.
\end{lemma}

\begin{proof}
Every set of at most two vertices that separates $T_D$ separates $B$, as the neighbourhoods of the components of $B-V(T_D)$ are cliques of $T_D$. The sets $A_D$ and $A_E$ are not separating triangles of $T_D$ by the choice of $Z$ in Lemma~\ref{lem:crossdec}, so they are boundaries of faces, and the vertices $w$ were put into other faces. When a piece is split in Lemma~\ref{lem:types}, $T_{D_2}$ is obtained by contracting $ap$, where the neighbours of $a$ are $p$, $b$ and $c$. So it is $T_D-a$ with the edges $pb$ and $pc$, drawn in the face that contained $a$. Hence $\{p,b,c\}$ is the boundary of a face, and the other triangles $A_E$ do not contain $a$ and stay boundaries of faces.

Let $\mathcal A$ be the set of these triangles. Contract in $F$, for each $A'\in\mathcal A$ with $A'\ne A$, one component of $B-A'$ that contains no vertex of $T_D$ to a vertex $w_{A'}$. The result contains the graph $J$ of Lemma~\ref{lem:wall} for $T=T_D$, since the edges of $T_D$ that are not in $B$ are inside sets in $\mathcal A$. So $Q$ is a minor as claimed if $t_1\ge t(Q)$.
\end{proof}

Let $D$ be a large piece and $A$ a set of three vertices that is $A_E$ for at least two children $E$ of $D$. Then these children are called \emph{siblings}, and we say that there is a \emph{hub} at $D$ and $A$. Consider the forest whose nodes are the small pieces of $B$ and the hubs, in which a small piece $E$ is joined to its parent if the parent is small, and each hub is joined to the small pieces among its siblings. The components of this forest are the \emph{regions} of $B$. Each edge of $B$ is \emph{assigned} to the piece $D$ that is the lower one of the homes of its ends. So its ends are in $N_D\cup A_D$, but not both in $A_D$. The edge inside the adhesion pair of $B$ is assigned to the top piece.

For a region $Z$ let $B_Z$ be the following graph. It contains $N_D\cup A_D$ and the edges assigned to $D$ for each small piece $D$ in $Z$, and the vertices of $A$ for each hub in $Z$. In addition it contains a copy of $Q$, with its roots identified with the vertices of the respective set,
\begin{itemize}
\item at $A_D$ for the highest piece $D$ in $Z$, if the parent of $D$ is a large piece of $B$ and $Z$ has no hub, and at $A$ for the hub at a large piece and $A$, if $Z$ has one,
\item at $A_E$ for each large piece $E$ whose parent is small and in $Z$, or which is one of the siblings of a hub in $Z$.
\end{itemize}
A region has at most one hub, and it is then at the top of the region.

\begin{lemma}\label{lem:regions}
\begin{enumerate}[(a)]
\item Each $B_Z$ is a minor of $B$, and its treewidth is bounded by a constant that depends on $H$.
\item Let $B'$ be a graph with a tree of pieces as above, where each large $T_D$ has a drawing in the plane, in which an edge may be drawn several times in parallel, such that the sets $A_D$ and $A_E$ with three vertices are boundaries of faces, and two different sets belong to different faces. If $H$ is a minor of $B'$, then $H$ is a minor of $B'_Z$ for a region $Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:faces} each copy of $Q$ is a minor of the side on which it replaces a part of $B$. These sides are disjoint for different copies, except for vertices in the adhesion sets, and $Q$ uses no edges inside them. For the treewidth note that the graphs $T_D$ of small pieces have treewidth at most $t_1$, and that the adhesion sets are cliques in them.

(b) The tree of pieces is divided into large pieces and regions. Two of them that are next to each other have a set $A$ of three vertices in common: a large piece and a large child without siblings, a large piece and a region below it, or a region and a large piece below it. The graph $B'$ is the union of the graphs on both sides of such a set, which have only $A$ in common, since each edge is assigned to one piece. By Lemma~\ref{lem:glue} $H$ is a minor of one of the two graphs in which the other side is replaced by $Q$. Repeat this with the remaining sets $A$ on the chosen side. In the end $H$ is a minor of a single part with copies of $Q$ at all its sets $A$. If it is a region $Z$, this is $B'_Z$. If it is a large piece $D$, each set $A_E$ is used for only one copy of $Q$, because siblings belong to a hub. So each copy of $Q$ can be drawn in its own face of the drawing of $T_D$, and $H$ is planar, a contradiction.
\end{proof}

\subsection{The labels}\label{sec:onelabels}

The labels are as in Section~\ref{sec:crosslabels}, with the following changes. Only large pieces are treated as planar there, and $t_1$ takes the place of $t$, so each vertex gets at most $\max(t_1,5)$ edges. In the common data of $D$ it is stored whether $D$ is large. The common data of a piece $E$ with parent $D$ also contain the following.
\begin{itemize}
\item A second order of $A_E$, given as a permutation of the order in Section~\ref{sec:crosslabels}. The order of Section~\ref{sec:crosslabels} is used only for the numbers at the corners of $\varphi$. In all other places ``vertex number $i$ of $A_E$'' refers to the second order.
\item For each $a_i\in A_E\setminus M_E$, the number $j$ such that $a_i$ is the vertex number $j$ of $A_D$.
\item If $D$ is large and $\abs{A_E}=3$, the siblings of $E$ are numbered $0,1,\dots$, and the data contain the number of $E$ and the name of the sibling before it. Without siblings the number is $0$. Siblings have the same second order. If $A_E\subseteq N_D$, the data also contain the name of the face of $T_D[N_D]$ with the boundary $A_E$ and the order in which the boundary visits $A_E$.
\end{itemize}

An edge of $T_D$ that is assigned to $D$ in $B$, and so is in $G$ or belongs to a part attached at its ends, is called \emph{firm}. The data of each edge of $T_D[N_D]$ say whether it is firm, and $v$ stores the set of all $a\in\alpha(v)$ for which $va$ is firm.

The graph $G^*$ has the vertex set $V(G)$. For small $D$ it contains $T_D[N_D]$, and for large $D$ the spanning tree of $T_D[N_D]$. For a piece $E$ with parent $D$ and $\abs{A_E}=3$, where $D$ is small, it contains the links of $E$ with all $p\in M_E$. For the other pieces $E$ with $A_E\ne\emptyset$ let $p$ be the first vertex of $M_E$ in the second order, and $y$ the end of the link of $p$ and $E$. If $\abs{A_E}\le2$ or $E$ has the number $0$, $G^*$ contains the link $py$. If $E$ has a sibling $E'$ before it and $y'$ is the end of the link of $p$ and $E'$, then $G^*$ contains the edge $yy'$. It is represented by the two links together. For this, the records of each link contain the complete list of its at most three edges in $G^*$ with their data. The vertex $p$ sees the records of all links at $p$. So it can compute from them which edges of $G^*$ belong to each of its links, and it checks that the list of each link consists of exactly these edges, also if it is empty, and that the data of an edge $yy'$ are the same at both links. So no vertex stores more than $O(1)$ additional data.

\paragraph{The treewidth of $G^*$ is bounded.} Each edge $py$ for a piece $E$ with number $0$ whose parent is large, and for a piece $E$ with $\abs{A_E}\le2$, is a bridge of $G^*$. Remove these edges. A component that remains contains the sets $N_D$ of the small pieces $D$ of a region, and the trees of the large pieces below this region. It can also be only the tree of a large piece. Each $T_D$ for a small $D$ has treewidth at most $t_1$ and contains $A_D$ and $A_E$ as cliques, and the links of $E$ in $G^*$ are edges of $T_E$. For a large $E$ the tree on $N_E$ together with $A_E$ has treewidth at most $4$. At a hub add the three vertices of $A$, and for the siblings $E_0,E_1,\dots$ with the ends $y_0,y_1,\dots$ of their links use a path of bags $A\cup\{y_i,y_{i+1}\}$, and add $y_i$ to all bags of the decomposition for $E_i$. So the treewidth is at most $\max(t_1,4)+1$.

\paragraph{The property.} The vertices and edges of $G^*$ get colours for the data that have constant size: whether the home is large, the size of $A_D$, the indices of the vertices in $\alpha(v)$ in the second order and which of these edges are firm, the numbers $j$ above, whether the number of the home among its siblings is $0$, the kind of each edge (firm or not, tree edge, link with the index of $p$ in $A_E$, link between siblings) and the direction of the links, also of those between siblings. So a piece has a sibling after it or before it exactly if such a link starts or ends in its set $N_E$. Consider the property that for each region $Z$ the graph $B_Z$ has no $H$ minor. It can be expressed in monadic second-order logic on the coloured graph $G^*$. The sets $N_D$ are the components without the links. The vertices of $B_Z$ are the vertices in the sets $N_D$ for the small pieces $D$ in $Z$, at most three \emph{further vertices} with the numbers $1,2,3$, and the vertices of the copies of $Q$. A copy at the top of $Z$ belongs to $Z$, and a copy for a large piece $E$ below $Z$ belongs to the end $y$ of the link of $E$ with the first vertex of $M_E$. So each vertex of $G^*$ stands for a bounded number of vertices of $B_Z$.

The further vertices are the set $A_E$ for the highest piece $E$ of $Z$, or for all siblings $E$ at the hub of $Z$. For these pieces, vertex number $i$ of $A_E$ is the further vertex number $i$. Every other piece $E$ that is in $Z$ or is a large piece below $Z$ has a small parent $D$ in $Z$ and $\abs{A_E}=3$. Then $G^*$ contains the links of $E$ with all $p\in M_E$. So vertex number $i$ of $A_E$ is the end $p$ of the link with index $i$, if there is one, and otherwise it is vertex number $j$ of $A_D$, where $j$ belongs to $i$. For each vertex $x$ of $B_Z$, the sets of pieces $E$ for which $x$ is vertex number $i$ of $A_E$, for $i=1,2,3$, are the smallest sets that are closed under these rules. So this relation is expressible with sets of vertices.

So by~\cite{meta} the vertices of $G^*$ can check this property and the bound for the treewidth with labels of $O(\log n)$ bits.

\paragraph{The local check.} The checks are \ref{d1} to \ref{d6} with these changes. In \ref{d1}, the edge $uv$ is marked as firm in the data of $uv$ for $D$, or in the set stored at $v$ or $u$, respectively. In \ref{d5} ``planar'' is replaced by ``large'', and a large piece has at least two vertices in $N_D$. Check \ref{d6} is the check for the new property, and the ends of each edge of $G^*$ also check that its kind and colour agree with the common data of the pieces. In \ref{d4}, $v\in M_E$ with home $D$ also checks the following for each link of $v$ and a piece $E$.
\begin{enumerate}[label=(E\arabic*)]
\item\label{e1} The numbers $j$ for $A_E\setminus M_E$ are correct with respect to the second orders of $A_E$ and $A_D$.
\item\label{e2} If $\abs{A_E}=2$, the edge inside $A_E$ is firm.
\item\label{e3} If $D$ is large and $\abs{A_E}=3$, then $A_E$ is the boundary of a face of $T_D$. If $A_E=\{p,q,r\}\subseteq N_D$ in the given order, $v$ checks that the named face is not $\varphi$ if $A_D\ne\emptyset$, and that the half-edge that enters $v$ from the vertex before it and the half-edge from $v$ to the vertex after it follow each other in the named face. If $A_E=\{p,r,a_i\}$ with $p,r\in N_D$, then one of the two half-edges between $p$ and $r$ is in $\varphi$, and $a_k=a_l=a_i$ for the second number $k$ of the corner at its tail and the first number $l$ of the corner at its head. Here $k=l$, except if this half-edge is the leader of $\varphi$, where $k=\abs{A_D}$ and $l=0$. If $A_E=\{p,a_i,a_j\}$, there is a corner of $\varphi$ at $p$ with two consecutive numbers $k,k+1$ between its numbers such that $\{a_k,a_{k+1}\}=\{a_i,a_j\}$.
\item\label{e4} If $D$ is large and $\abs{A_E}=3$, no other piece with a link at $v$ and the same adhesion set has the same number as $E$. If the number of $E$ is not $0$, then there is a link of $v$ and the piece $E'$ that is named as the sibling before $E$, $A_{E'}=A_E$ in the same second order, and the number of $E'$ is smaller by one.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
\emph{Completeness.} By Lemma~\ref{lem:regions}(a) the graphs $B_Z$ have no $H$ minor, and by Lemma~\ref{lem:faces} the faces exist. If $A_E\subseteq N_D$, this face of $T_D$ is not $\varphi$, since $A_D$ is drawn in $\varphi$. Different sets $A_E$ for the same large piece $D$ belong to different faces, since $T_D$ is $3$-connected with at least five vertices.

\emph{Soundness.} Let all vertices accept. As in the proof of Theorem~\ref{thm:cross} the labels define the pieces and graphs $T_D$, each set $A_E$ is a clique in $T_D$ for the parent $D$ of $E$, and $G$ is a subgraph of the union of the $T_D$. Cut the tree of pieces at all pieces $E$ with $\abs{A_E}\le2$. For each remaining part let $B'$ be the graph with the vertices in the sets $N_D\cup A_D$ and the firm edges, and with the edge inside the adhesion set of the highest piece if this set has two vertices. By \ref{d1}, each edge of $G$ is firm in the home $D$ of one of its ends, and its ends are in $N_D\cup A_D$. By \ref{e2} the edge inside $A_E$ is an edge of $B'$ if $\abs{A_E}=2$. So $G$ is a subgraph of a graph that is obtained from the graphs $B'$ by clique sums over at most two vertices.

Let $D$ be large. By \ref{d5}, $T_D[N_D]$ has an embedding in the plane, and the clique $A_D$ can be drawn in $\varphi$. For every corner of $\varphi$ at a vertex $v$ and every $k$ between its numbers with $a_k\in\alpha(v)$ we draw one edge from $v$ to $a_k$. So some edges are drawn several times in parallel, and a corner with the numbers $0$ and $\abs{A_D}$ gets two edges to this vertex. By \ref{e3} the sets $A_E$ with three vertices are boundaries of faces: if $A_E\subseteq N_D$, the face is not $\varphi$, so nothing is drawn in it, and otherwise the face is at an edge or a corner of $\varphi$. By \ref{e4} two pieces $E$ with the same set $A_E$ are siblings with different numbers, and each number except $0$ has the number before it. So they belong to a hub, and $G^*$ contains the links between them. Different sets $A_E$ belong to different faces, as their boundaries are different. The set $A_D$ is the boundary of a face as well if $\abs{A_D}=3$, as $T_D[N_D]$ is connected and so lies on one side of this triangle. So $B'$ satisfies the conditions of Lemma~\ref{lem:regions}(b), where regions and the graphs $B'_Z$ are defined as for $B$. By \ref{d6} no graph $B'_Z$ has an $H$ minor. So no $B'$ has an $H$ minor. Since $H$ is $3$-connected, $G$ is $H$-minor-free.
\end{proof}

\section{The excluded minor \texorpdfstring{$K_{3,4}$}{K3,4}}\label{sec:k34}

Let $H$ be $K_{3,4}$ or $K_{3,4}^+$. Both graphs are $3$-connected and nonplanar, and they are minors of a graph that can be drawn with one crossing: take a cycle with the vertices $1,a_1,2,b_2,4,a_2,3,b_1$ in this order, a vertex $c$ inside it that is adjacent to $1,2,3$ and $4$, and outside it the crossing edges $a_1a_2$ and $b_1b_2$ and the edge $a_1b_1$. After the contraction of $a_1a_2$ and $b_1b_2$ to $a$ and $b$, each of $a,b,c$ is adjacent to $1,2,3$ and $4$, and $a$ is adjacent to $b$. Lemma~\ref{lem:glue} and Lemma~\ref{lem:regions}(b) need that $H$ is one-sided, and $H$ is not. Everything else in Sections~\ref{sec:cross} and~\ref{sec:one} can be used for $H$. In place of this we show that the $3$-connected $H$-minor-free graphs are one-sided at all sets next to a large piece. It follows that such a graph is a graph of bounded treewidth to which planar graphs are attached, and each of them at only one set of three vertices.

\subsection{The structure}

Let $B$ be a $3$-connected part of an $H$-minor-free graph, with the pieces, the large pieces and the regions of Section~\ref{sec:regions}, where $t_1$ is large. As in the proof of Lemma~\ref{lem:regions}(b), the tree of pieces of $B$ is divided into \emph{segments}, which are the large pieces and the regions. Two segments that are next to each other have a set $A$ of three vertices in common, and at least one of them is a large piece. For a large piece $D$ let $\mathcal A(D)$ be the family of these sets, so $\mathcal A(D)$ consists of $A_D$, if $\abs{A_D}=3$, and all $A_E$ with $\abs{A_E}=3$ for children $E$ of $D$. For $A\in\mathcal A(D)$ let $X(D,A)$ be the union of the components of $B-A$ that contain vertices of $T_D$, and let $Y(D,A)$ be the union of the others. The set $A$ is the boundary of a face of the $3$-connected planar graph $T_D$, so $T_D-A$ is connected. The edges of $T_D$ that are not in $B$ can be replaced by paths through components of $B-V(T_D)$, which do not meet $A$. So $X(D,A)$ is connected. Flat pairs are defined as for $H$, with $B$ in place of $H$, so $(Y,A)$ is flat if $B[Y\cup A]$ without the edges inside $A$, with a new vertex joined to $A$, is planar.

\begin{lemma}\label{lem:flat}
For each large piece $D$ and each $A\in\mathcal A(D)$, at least one of $(X(D,A),A)$ and $(Y(D,A),A)$ is flat.
\end{lemma}

\begin{proof}
Suppose that neither is flat. Then $B[Y(D,A)\cup A]$ has a double claw at $A$ without edges inside $A$. This follows from Lemma~\ref{lem:side} if $Y(D,A)$ is connected, and otherwise two of its components give it. If $(Y(D,A'),A')$ is flat for all $A'\in\mathcal A(D)$ with $A'\ne A$, then these parts can be drawn in the faces $A'$ of $T_D$, and $(X(D,A),A)$ is flat, since $A$ is the boundary of a face of $T_D$ as well. So there is an $A'\ne A$ in $\mathcal A(D)$ for which $(Y(D,A'),A')$ is not flat, and $B[Y(D,A')\cup A']$ has a double claw at $A'$ in the same way. The sets $Y(D,A)$ and $Y(D,A')$ are disjoint.

The graph $T_D$ is $3$-connected, so it contains three disjoint paths $R_1,R_2,R_3$ from $A$ to $A'$, each with only its ends in $A\cup A'$. For a vertex in $A\cap A'$ the path is this vertex. \emph{Two of these paths are connected in $T_D$ by an edge that is not inside $A$ or inside $A'$, or by a path with at least one inner vertex, whose inner vertices are not on $R_1,R_2,R_3$.} Suppose not. Then each component of $T_D$ without the three paths has neighbours on only one of them. Let $W_i$ be $R_i$ together with the components that have neighbours on $R_i$. The only edges between different sets $W_i$ are inside $A$ or inside $A'$, so they have their ends in the ends of $R_1,R_2,R_3$. If $W_i$ contains a vertex that is not an end of $R_i$, then the at most two ends of $R_i$ separate it from the other two paths, a contradiction. So $T_D$ has at most six vertices. This is not possible, since its treewidth is large.

The edges of $T_D$ that are not in $B$ are inside sets of $\mathcal A(D)$. Those that are inside a set $A''$ other than $A$ and $A'$ are obtained by contractions in $B[Y(D,A'')\cup A'']$, as in Lemma~\ref{lem:crossdec}(b), since $Y(D,A'')$ has at least two vertices by the choice of the pieces, and the sets $Y(D,A'')$ are disjoint from each other and from the two double claws. The three paths and the connection contain no edge inside $A$ or $A'$. Now unite, for $i=1,2,3$, the path $R_i$ with the sets of the two double claws that contain its ends. These three sets and the four further sets of the double claws give a $K_{3,4}$ minor of $B$, and the connection adds an edge between two of the three sets. So $K_{3,4}^+$ and $K_{3,4}$ are minors of $B$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:core}
Let $B$ be nonplanar. Then there is a region $Z$ of $B$ such that for each large piece $D$ next to $Z$ and the set $A$ that they have in common, $(X(D,A),A)$ is flat.
\end{lemma}

\begin{proof}
Let $D$ be a large piece, and let $A\in\mathcal A(D)$ be the set that it has in common with a segment $Z'$ next to it. If both $(X(D,A),A)$ and $(Y(D,A),A)$ are flat, two drawings in discs can be glued together along $A$, and $B$ is planar, a contradiction. So exactly one of them is flat by Lemma~\ref{lem:flat}. Direct the edge $DZ'$ of the tree of segments from $D$ to $Z'$ if $(X(D,A),A)$ is flat, and from $Z'$ to $D$ otherwise. If $Z'$ is a large piece as well, this is the same for both, since $X(Z',A)=Y(D,A)$ in this case. To see this, let $E$ be the lower one of $D$ and $Z'$. There is no hub at $A$, so $E$ has no siblings with this adhesion set, and $B-A$ has exactly two components, $C_E$ and the rest. They contain the vertices outside $A$ of the two torsos. In a finite tree with directed edges there is a node to which all its edges are directed. If it is a large piece $D$, then all $(Y(D,A),A)$ with $A\in\mathcal A(D)$ are flat, so they can be drawn in the faces of $T_D$, and $B$ is planar, a contradiction. So it is a region.
\end{proof}

We now join pieces of $B$. If $B$ is planar, $B$ is a single piece, which is called large in this section, also if its treewidth is small. If $B$ is nonplanar, take a region $Z$ as in Lemma~\ref{lem:core}. The pieces in $Z$ stay as they are. For each large piece $D$ next to $Z$, $D$ is joined with other pieces to one piece, which is called large. Let $A$ be the set that $D$ and $Z$ have in common.
\begin{itemize}
\item If $D$ is below $Z$, or is one of the siblings at the hub of $Z$, $D$ and all pieces below it are joined to a piece $L$ without children in $B$, with the parent of $D$ in $Z$ or above $Z$ as its parent, $A_L=A$ and $N_L=C_D=X(D,A)$.
\item If $D$ is above $Z$, all pieces that are neither in $Z$ nor below $Z$ are joined to the new root piece $L$ of $B$, with $N_L=X(D,A)\cup A$. Its children in $B$ are the highest piece of $Z$ or all siblings at the hub of $Z$, all with the adhesion set $A$.
\end{itemize}
If $Z$ contains the root of $B$, there is no piece of the second kind.

\begin{lemma}\label{lem:join}
These pieces have the properties of Lemmas~\ref{lem:crossdec} and~\ref{lem:types}. For each large piece $L$, $T_L$ is planar, and there is at most one set of three vertices that is $A_L$ or $A_E$ for a child $E$ of $L$. This set is the boundary of a face of $T_L$.
\end{lemma}

\begin{proof}
The sets $C_E$ and $A_E$ of the pieces $E$ in $Z$ have not changed, and the pieces of the first kind have the sets $C_D$ and $A_D$ of the large piece $D$. So (a) of Lemma~\ref{lem:crossdec} holds, and each piece in $Z$ is still plain or a step. A piece without children is plain, and nothing is required for the root. If $L$ is the root, it contains all vertices of the old root, since these are in $X(D,A)\cup A$. The torso $T_L$ is $B[X(D,A)\cup A]$ with all edges inside $A$. It is planar since $(X(D,A),A)$ is flat, and it is a minor of $B$ as in Lemma~\ref{lem:crossdec}(b). As $X(D,A)$ is connected and $A$ is the set of its neighbours, $T_L$ is $3$-connected, as $B_K$ in the proof of Lemma~\ref{lem:crossdec}. The graph $T_L-A$ is connected, so $A$ is the boundary of a face. If $L$ is the root, $T_L$ also stays connected if the at most two vertices of the adhesion set of $B$ are removed.
\end{proof}

For a region $Z$ as in Lemma~\ref{lem:core} the graph $B_Z$ is defined as in Section~\ref{sec:regions}, with a copy of $Q$ for each large piece next to $Z$. By Lemma~\ref{lem:faces} the graph $B[X(D,A)\cup A]$ without the edges inside $A$ contains $Q$ as a minor in which the branch sets of the roots contain the vertices of $A$, since $D$ is a large piece in the sense of Section~\ref{sec:regions}. So $B_Z$ is a minor of $B$ as in Lemma~\ref{lem:regions}(a), and it has no $H$ minor. It is the same graph for the old and the new pieces, since the pieces in $Z$, the edges assigned to them and the sets with a copy of $Q$ have not changed.

\begin{lemma}\label{lem:flatglue}
Let $F_1$ and $F_2$ be graphs whose common vertices form a set $A$ with $\abs A=3$, and let $F_2$ without the edges inside $A$ and with a new vertex $z$ joined to $A$ be planar. If $H$ is a minor of $F_1\cup F_2$, then $H$ is a minor of $F_1$ with a copy of $Q$ whose roots are identified with $A$.
\end{lemma}

\begin{proof}
We use the notation of the proof of Lemma~\ref{lem:glue}: $S$ is the set of vertices of $H$ whose branch sets meet $A$, and $X$ and $Y$ are the sets of the other vertices whose branch sets are in $F_1$ and in $F_2$. If $Y=\emptyset$, the triangle on the roots of $Q$ replaces $F_2$. If $X=\emptyset$, then $H$ is a minor of $F_2$ with all edges inside $A$, and this graph is planar, a contradiction. Otherwise $\abs S=3$, as $H$ is $3$-connected, and each branch set of $S$ contains exactly one vertex of $A$. So the parts of the model in $F_2$ show that $H[Y\cup S]$ without the edges inside $S$ and with a new vertex joined to $S$ is a minor of $F_2$ without the edges inside $A$ and with $z$. So $(Y,S)$ is flat, and the parts in $F_2$ can be replaced by a model in $Q$.
\end{proof}

\subsection{The labels}

The labels are those of Section~\ref{sec:onelabels} for the new pieces, with the following change. The common data of a large piece $D$ also contain a set $A^*(D)$, which is empty or has three vertices: the set $A_E$ of the children $E$ with $\abs{A_E}=3$, if there are any. In \ref{d4}, $v\in M_E$ with home $D$ also checks the following for each link of $v$ and a piece $E$.
\begin{enumerate}[label=(E\arabic*),start=5]
\item\label{e5} If $D$ is large and $\abs{A_E}=3$, then $\abs{A_D}\le2$, and $A_E$ and $A^*(D)$ are equal as sets.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:k34}]
\emph{Completeness.} The parts that are not $3$-connected and their pieces are as before. By Lemma~\ref{lem:join} the proof of Lemma~\ref{lem:crossload} applies to the new pieces, so the paths have the same bounds, and all faces exist that are needed in \ref{e3}. Two siblings that are large are possible only at the hub of $Z$, which is covered by Section~\ref{sec:onelabels}. The small pieces still have treewidth at most $t_1$, so $G^*$ has the same bound for its treewidth. The regions that are defined by the labels are the regions $Z$ of Lemma~\ref{lem:core} and regions in the parts that are not $3$-connected, which are an edge, a cycle or a vertex. So the graphs $B_Z$ have no $H$ minor.

\emph{Soundness.} Let all vertices accept. As in the proof of Theorem~\ref{thm:one}, $G$ is a subgraph of a graph that is obtained by clique sums over at most two vertices from graphs $B'$ with a tree of pieces, in which all adhesion sets except that of the highest piece have three vertices. Let $B'$ be one of them. By \ref{e5}, a large piece $D$ of $B'$ has no children in $B'$, or it is the highest piece of $B'$, and all its children in $B'$ have the same adhesion set $A^*(D)$. If $B'$ has only one piece and it is large, $B'$ is planar and has no $H$ minor. Otherwise let $Z$ be the union of the small pieces of $B'$, and of the hub at $A^*(D)$ if the highest piece $D$ is large and has at least two children. If $Z$ is empty, $B'$ has two pieces, which are both large. If $Z$ is not empty, it is one region, and all other pieces are large and next to it.

Let $D$ be a large piece of $B'$ and $A$ the set that it has in common with the rest of $B'$. By \ref{d5} and \ref{e3}, $T_D$ is planar with $A$ as the boundary of a face. So Lemma~\ref{lem:flatglue} can be used with the part of $B'$ that is assigned to $D$ as $F_2$, and this part can be replaced by a copy of $Q$. Suppose that $H$ is a minor of $B'$. If $Z$ is not empty, we use this for each large piece, and $H$ is a minor of $B'_Z$, which contradicts \ref{d6}. If $B'$ consists of two large pieces, we use it for one of them, and $H$ is a minor of a planar graph, a contradiction. So no graph $B'$ has an $H$ minor. Since $H$ is $3$-connected, $G$ is $H$-minor-free.
\end{proof}

\section{Excluded minors that are not \texorpdfstring{$3$}{3}-connected}\label{sec:notthree}

Let $H$ be as in Theorem~\ref{thm:all}. For planar $H$ the theorem is contained in~\cite{rs,meta}, so let $H$ be nonplanar. The proof follows Section~\ref{sec:one}. There are two new points. In a graph $H$ that is not $3$-connected, a separator $S$ can have a side that is not flat on both sides, and then a different part of $H$ has to be moved (Lemma~\ref{lem:moving}). And the tree of pieces can no longer be cut at the sets of one or two vertices, so the regions extend through all parts of $G$.

\subsection{Moving a part of \texorpdfstring{$H$}{H}}\label{sec:moving}

Flat pairs are now defined for all sets $S$ with $\abs S\le3$: $(X,S)$ is flat if $H[X\cup S]$ without the edges inside $S$, together with a new vertex $z$ joined to all vertices of $S$, is planar. Then $H[X\cup S]$ with all edges inside $S$ can be drawn in a disc with $S$ on its boundary. For $\abs S=2$ this means that $H[X\cup S]$ is planar also with the edge inside $S$. We write $W+ab$ for the graph $W$ with the edge $ab$.

\begin{lemma}\label{lem:twosum}
Let $H$ be nonplanar and a minor of a graph $H_0$ that is drawn with one crossing, of the edges $e$ and $f$.
\begin{enumerate}[(a)]
\item If $H=W\cup U$, where $W$ and $U$ have at most one common vertex, then $W$ or $U$ is planar.
\item Let $H=W\cup U$, where $W$ and $U$ have exactly the common vertices $a$ and $b$, and each of $W$ and $U$ contains a path from $a$ to $b$. Then $W+ab$ or $U+ab$ is planar.
\end{enumerate}
\end{lemma}

\begin{proof}
Take a model of $H$ in $H_0$, and let $c$ be the crossing point of $e$ and $f$. No branch set contains both $e$ and $f$: otherwise replace $e$ and $f$ by a vertex $c$ joined to their four ends. This gives a planar graph with the minor $H$, a contradiction. If one of the two edges is not used, $H$ is planar as well.

(a) Suppose that $W$ and $U$ are nonplanar. Then the model of $W$ uses $e$ and $f$, and so does the model of $U$. An edge that is used by both is in the branch set of the common vertex. So $e$ and $f$ are both in this set, a contradiction.

(b) Suppose that $W+ab$ and $U+ab$ are nonplanar. Let $M_a$ and $M_b$ be the branch sets of $a$ and $b$ with the edges that connect them. By the above, each of $e$ and $f$ is in $M_a$, or in $M_b$, or belongs to $W$, or belongs to $U$, where the last two mean that it is used for a vertex of $W$ or $U$ other than $a$ and $b$ or for an edge of $W$ or $U$. The edge $ab$, if $H$ has it, is assigned to one of the two graphs. If $W$ then has no path from $a$ to $b$, $ab$ is an edge of $H$ and $W+ab$ is obtained from $W$ by adding an edge between two components. So a component of $W$ is nonplanar. It has at most one vertex in common with $U+ab$, which is a nonplanar subgraph of $H$, a contradiction to (a). The same holds for $U$. So $W$ and $U$ still contain a path from $a$ to $b$ each, and they have no common edge.

\emph{Neither $e$ nor $f$ is in $M_a$ or $M_b$.} If both belong to $U$, then $M_a$, $M_b$ and the model of $W$ are drawn without a crossing, and the path from $a$ to $b$ in $U$ gives a curve from $M_a$ to $M_b$ that is disjoint from the model of $W$, where at $c$ the curve can change from $e$ to $f$. So $W+ab$ is planar, a contradiction. In the same way not both belong to $W$. So let $e$ belong to $W$ and $f$ to $U$. If $U$ has a path from $a$ to $b$ whose model does not use $f$, it gives such a curve again, and $W+ab$ is planar. So every such path in $U$ uses $f$, and every such path in $W$ uses $e$. Then the model of $W$ together with $M_a$ and $M_b$ falls apart without $e$ into a part $W_a$ with $M_a$ and a part $W_b$ with $M_b$, and further parts that are connected to neither of them. Let $u$ and $u'$ be the ends of $e$ in $W_a$ and $W_b$. The graph $W+ab$ is a minor of the graph that consists of $W_a$, $W_b$, the further parts and the two edges $uu'$ and $ab$. The further parts are planar. So $W_a$ with an edge from $M_a$ to $u$ is nonplanar, or $W_b$ with an edge from $M_b$ to $u'$ is. By symmetry let it be $W_a$. A path in $U$ from $a$ to $b$ gives a curve from $M_a$ along this path to $f$, along $f$ to $c$, and from $c$ along $e$ to $u$. It is disjoint from the drawing of $W_a$ except for its ends, a contradiction. If $u$ is in $M_a$, no curve is needed.

\emph{Exactly one of them is, say $e$ in $M_a$ and $f$ not.} If $f$ does not belong to $U$, then the model of $U$ with $M_a$ and $M_b$ is drawn without a crossing. The path from $b$ to $a$ in $W$ gives a curve from $M_b$ that ends where it meets $M_a$ for the first time, possibly in $c$. So $U+ab$ is planar, a contradiction. If $f$ belongs to $U$, the same holds for $W$.

\emph{One is in $M_a$ and one in $M_b$, say $e$ in $M_a$ and $f$ in $M_b$.} If $M_a$ is connected without $e$, or $M_b$ without $f$, $H$ is planar. So $M_a$ without $e$ has two parts $A_1$ and $A_2$, and $M_b$ without $f$ has two parts $B_1$ and $B_2$. The graph $W+ab$ is obtained from graphs that have only the edge $ab$ in common, one for each component of $W-\{a,b\}$. So there is a component $K$ of $W-\{a,b\}$ for which $H[K\cup\{a,b\}]$ with the edge $ab$ is nonplanar. The model of $K$ has edges to all four parts: if for example it has none to $B_2$, omit $B_2$ and the half of $f$ between $c$ and $B_2$. Then $M_a$, $B_1$ and $K$ are drawn without a crossing, and the half of $f$ between $B_1$ and $c$ is a curve from $B_1$ to $M_a$. So the graph is planar, a contradiction. In the same way there is a component $K'$ of $U-\{a,b\}$ whose model has edges to all four parts. Put a vertex at $c$. Then $c$, $K$ and $K'$ are three disjoint connected sets that are adjacent to the four disjoint connected sets $A_1,A_2,B_1,B_2$ in a planar graph. So $K_{3,3}$ is a minor of a planar graph, a contradiction.
\end{proof}

\begin{lemma}\label{lem:moving}
Let $S$ be a set of at most three vertices of $H$, and let the components of $H-S$ be divided into two classes with the unions $X$ and $Y$. Then there are a nonempty union $C$ of components of $H-S$ with $C\subseteq X$ or $C\subseteq Y$, and a set $S'\subseteq S$ that contains all neighbours of $C$, such that $(V(H)\setminus(C\cup S'),S')$ is flat.
\end{lemma}

\begin{proof}
Suppose not. We write $N(K)$ for the set of neighbours of a component $K$ of $H-S$, and $R(K)=V(H)\setminus(K\cup N(K))$. With $C=K$ and $S'=N(K)$ no pair $(R(K),N(K))$ is flat.

(1) \emph{If $\abs{N(K)}\le1$, then $(K,N(K))$ is flat}, by Lemma~\ref{lem:twosum}(a), since $H[R(K)\cup N(K)]$ is nonplanar.

(2) \emph{If $\abs{N(K)}=2$, then $(K,N(K))$ is flat.} Suppose not, and let $N(K)=\{s,t\}$. If $H-K$ contains a path from $s$ to $t$, Lemma~\ref{lem:twosum}(b) for $H[K\cup\{s,t\}]$ without the edge $st$ and $H-K$ is a contradiction. Otherwise $s$ and $t$ are in different components of $H-K$, and $H-K$ with the edge $st$ is nonplanar. So a component of $H-K$ is nonplanar. If it contains at most one vertex of $S$, all components $K'$ of $H-S$ in it have $\abs{N(K')}\le1$, and it is obtained by gluing planar graphs at one vertex by (1), a contradiction. So it contains two vertices of $S$, and by symmetry let these be $s$ and the third vertex $r$ of $S$. We denote this component by $H_s$. All components $K'$ of $H-S$ in $H_s$ have $N(K')\subseteq\{s,r\}$. If $(K',N(K'))$ is flat for all of them, $H_s$ with the edge $sr$ is planar, a contradiction. So by (1) there is a component $L$ with $N(L)=\{s,r\}$ for which $(L,\{s,r\})$ is not flat. If $H-L$ contains a path from $s$ to $r$, Lemma~\ref{lem:twosum}(b) is a contradiction as before. Otherwise every other component of $H-S$ in $H_s$ has at most one neighbour in $\{s,r\}$, so it is planar with this neighbour by (1). As $H_s$ is nonplanar, $H[L\cup\{s,r\}]$ is nonplanar. The graph $H-L$ is also nonplanar, since $(R(L),\{s,r\})$ is not flat and $s$ and $r$ are in different components of $H-L$. So one component $J$ of $H-L$ is nonplanar. It contains at most one of $s$ and $r$. This contradicts Lemma~\ref{lem:twosum}(a) for the nonplanar graph $J\cup H[L\cup\{s,r\}]$, which is a minor of $H_0$ as well.

(3) \emph{So $\abs S=3$, and $X$ and $Y$ each contain a component $K$ with $N(K)=S$.} The sets $X$ and $Y$ are not empty: if one of them is empty, the other one can be taken as $C$ with $S'=S$, since $(\emptyset,S)$ is flat. If all components in $X$ have at most two neighbours, $(X,S)$ is flat: by (1) and (2) they can be drawn in a disc with $S$ on the boundary, next to the edges between the vertices of $S$. Then $C=Y$ and $S'=S$ are possible, a contradiction. The same holds for $Y$.

(4) Let $H_X$ be $H[X\cup S]$ without the edges inside $S$ and with a new vertex $z$ joined to $S$, and let $H_Y$ be the same for $Y$ with a new vertex $z'$. By (3) both are minors of $H$. Both are nonplanar, since otherwise $C=Y$ or $C=X$ is possible with $S'=S$. We show that \emph{$H_X-z$ has a double claw at $S$.} The graph $H_X$ has a nonplanar $3$-connected component $T$, that is, a nonplanar torso in the decomposition of $H_X$ at cut vertices and separating pairs.

Suppose that $z$ is not in $T$. Then $H_X=W\cup U$, where $W$ and $U$ have at most two common vertices, different from $z$, $z\in U$, and $W$ contains $T$ as a minor, if the edge between the two common vertices is added. Every vertex of $S$ is in $U$, as it is a neighbour of $z$. If there are two common vertices $a$ and $b$, we can choose $W$ and $U$ such that each of them contains a path from $a$ to $b$. Let $U'$ be the union of $H[S]$, $H[Y\cup S]$ and $U-z$. Then $H=W\cup U'$, and $W$ and $U'$ have the same common vertices as $W$ and $U$. Let $K$ be a component of $X$ with $N(K)=S$. In $U'$, with the edge $ab$ if there are two common vertices, the set $K\cap U$ is not empty, connected, and has all vertices of $S$ as neighbours: a path through $W$ can be replaced by the edge $ab$, and $K$ is not contained in $W-\{a,b\}$, since $S$ is not contained in $\{a,b\}$. So $H_Y$ is a minor of $U'$ or of $U'+ab$, and this graph is nonplanar. The graph $W$ or $W+ab$ is nonplanar as well. If there is at most one common vertex, this contradicts Lemma~\ref{lem:twosum}(a). If there are two, $U'$ contains a path from $a$ to $b$, since the path in $U$ can use a component of $Y$ with the neighbours $S$ in place of $z$. So it contradicts Lemma~\ref{lem:twosum}(b).

So $z$ is in $T$. Then $z$ has degree $3$ in $T$, and its neighbours $p_1,p_2,p_3$ in $T$ belong to the three vertices $s_1,s_2,s_3$ of $S$: either $p_i=s_i$, or $\{z,p_i\}$ separates $s_i$ from the other vertices of $T$. By Lemma~\ref{lem:claw}, $T-z$ has a double claw at $\{p_1,p_2,p_3\}$. The graph $T$ is a minor of $H_X$: replace each edge of $T$ that is not in $H_X$ by a path through a part of $H_X$ that is attached at its two ends, with different parts for different edges, and delete everything else. Since $z$ has degree $3$ in $T$ and in $H_X$, these paths and edges use all three edges $zs_i$ at $z$. So for each $i$ the edge $zp_i$ of $T$ is the edge $zs_i$, or it comes from a path that begins with $zs_i$. Contract the part of this path from $s_i$ to $p_i$ into $p_i$. It does not contain $z$. In this model of $T$ the branch set of $z$ is $\{z\}$, and the branch set of $p_i$ contains $s_i$. So $H_X-z$ has a double claw at $S$.

In the same way $H_Y-z'$ has a double claw at $S$. Both are in $H$, they have only $S$ in common, and together they are a $K_{3,4}$ minor of $H$, as in Lemma~\ref{lem:onesided}, a contradiction.
\end{proof}

From now on let $Q$ be a planar graph that is drawn in a disc with three roots on its boundary and has the following property: for each flat pair $(X,S)$ of $H$ with $\abs S\le3$, and for all disjoint nonempty sets $\varrho(s)$ of roots for $s\in S$, the graph $H[X\cup S]$ with all edges inside $S$ is a minor of $Q$ in which the branch set of each $s$ contains $\varrho(s)$. Such a $Q$ exists: draw $H[X\cup S]$ in a disc and replace each $s$ by a connected set that reaches the roots in $\varrho(s)$. As there are only three roots, sets $\varrho(s)$ with several roots do not cross.

\begin{lemma}\label{lem:allglue}
Let $F_1$ and $F_2$ be graphs whose common vertices form a set $A$ with $\abs A\le3$. If $H$ is a minor of $F_1\cup F_2$, then $H$ is a minor of $F_1$ or of $F_2$ with a copy of $Q$ in which $\abs A$ of the roots are identified with the vertices of $A$.
\end{lemma}

\begin{proof}
Take a model of $H$ in $F_1\cup F_2$. Let $S$ be the set of vertices of $H$ whose branch sets meet $A$, and let $X$ and $Y$ be the sets of the other vertices whose branch sets are in $F_1$ and in $F_2$. There are no edges between $X$ and $Y$, so $X$ and $Y$ are unions of components of $H-S$. Let $C$ and $S'$ be as in Lemma~\ref{lem:moving}, and by symmetry let $C\subseteq Y$. Keep the branch sets of $C$ in $F_2$, and all edges inside $C$. For $s\in S'$ let $\varrho(s)$ be the set of roots that are identified with the vertices of $A$ in the branch set of $s$. Take the model of $H[V(H)\setminus C]$ in $Q$ for the flat pair $(V(H)\setminus(C\cup S'),S')$ and the sets $\varrho(s)$. For $s\in S'$ add to its set in $Q$ the vertices of its old branch set in $F_2$. Each component of this part contains a vertex of $A$, since the old branch set was connected and meets $A$. So the new set is connected. The edges between $C$ and $S'$ are in $F_2$. So this is a model of $H$ in $F_2$ with $Q$.
\end{proof}

\subsection{Regions in \texorpdfstring{$G$}{G}}

Let $G$ be connected and $H$-minor-free. We use the tree of all pieces of $G$ of Section~\ref{sec:crossload}, and large and small pieces as in Section~\ref{sec:regions}, where $t_1$ is chosen large enough for the graph $Q$ of Section~\ref{sec:moving}. The siblings and hubs are defined as there, only for sets $A_E$ with three vertices. The \emph{regions} are now the components of the forest on all small pieces of $G$ and all hubs, in which a small piece is joined to its parent if the parent is small, and each hub to the small pieces among its siblings. So a region can contain pieces of many parts of $G$. Each edge of $G$ is assigned to the piece that is the lower one of the homes of its ends. An edge of $T_D$ is now called \emph{firm} if it is an edge of $G$.

For a region $Z$ let $G_Z$ be the graph with the vertices in $N_D\cup A_D$ and the edges of $G$ assigned to $D$ for all small $D$ in $Z$, and with the vertices of $A$ for a hub in $Z$, together with copies of $Q$ whose roots are identified with the vertices of the sets that $Z$ has in common with the large pieces next to it:
\begin{itemize}
\item at $A_D$ for the highest piece $D$ in $Z$ if its parent is large and $Z$ has no hub, and at $A$ for the hub in $Z$,
\item at $A_E$ for each large piece $E$ whose parent is in $Z$, or which is a sibling at the hub of $Z$.
\end{itemize}
The sets $A_D$ and $A_E$ can have one, two or three vertices, and then as many roots of $Q$ are used.

\begin{lemma}\label{lem:allfaces}
Let the tree of pieces be divided into two sides at a set $A$ that a large piece $D$ has in common with a child, a hub or its parent, and let $F$ be the union of the edges of $G$ that are assigned to pieces on the side of $D$, without the edges inside $A$. Then $F$ contains $Q$ as a minor such that the branch sets of $\abs A$ roots contain the vertices of $A$, for every choice of these roots and every order.
\end{lemma}

\begin{proof}
Each edge of $T_D$ that is not in $G$, not inside $A$ and not inside a set $A_D$ or $A_E$ with three vertices is inside a set $A'\ne A$ of two vertices. At $A'$ a part of $G$ is attached to $D$, or $A'=A_D$. In both cases there is a path between the two vertices of $A'$ outside $T_D$ on the side of $D$. These paths are disjoint for different $A'$ except for their ends. For the sets $A'\ne A$ with three vertices we use the components of $B-A'$ as in Lemma~\ref{lem:faces}, where missing edges of $B$ are replaced in the same way by paths through parts that are attached at their ends. This can also be the part above $B$, if the missing edge is the one inside the adhesion pair of $B$. Such a pair of ends is not contained in $A$, as one of the ends is in the component, and so the part is on the side of $D$. So $F$ contains as a minor the graph $J$ that is obtained from $T_D$ by deleting the edges inside $A$ and by replacing, for each $A'\ne A$ with three vertices, the edges inside $A'$ by a vertex $w_{A'}$ joined to $A'$. The rest is as in Lemma~\ref{lem:wall}, whose proof also holds for a set $A$ that consists of one vertex or of the two ends of an edge: $A$ is on a common face of $J$, and there are $\abs A$ disjoint paths from $A$ to a large wall in $J$, which use no edge inside $A$.
\end{proof}

\begin{lemma}\label{lem:allregions}
\begin{enumerate}[(a)]
\item Each $G_Z$ is a minor of $G$, and its treewidth is bounded by a constant that depends on $H$.
\item Let $G'$ be a graph with a tree of pieces as above, where each large $T_D$ has a drawing in the plane as in Lemma~\ref{lem:regions}(b), and let the regions and the graphs $G'_Z$ be defined as for $G$. If $H$ is a minor of $G'$, then $H$ is a minor of $G'_Z$ for a region $Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is proved as in Lemma~\ref{lem:regions}, with Lemma~\ref{lem:allfaces} in place of Lemma~\ref{lem:faces}. For (b), the tree of pieces is divided into large pieces and regions. Two of them that are next to each other have a set $A$ with $\abs A\le3$ in common, and $G'$ is the union of the graphs on both sides, which have only $A$ in common, since each edge is assigned to one piece. By Lemma~\ref{lem:allglue} one side can be replaced by $Q$. In the end $H$ is a minor of a single part with copies of $Q$ at all its sets $A$. If it is a region, this is $G'_Z$. If it is a large piece $D$, the copies of $Q$ at sets of three vertices can be drawn in different faces, as in Lemma~\ref{lem:regions}. The copies at a set $A_E$ or $A_D$ with two vertices can be drawn next to each other along the edge between these two vertices, and those at a single vertex next to this vertex. So $H$ is planar, a contradiction.
\end{proof}

\subsection{The labels}

The labels are those of Section~\ref{sec:onelabels} with the following changes. Firm edges are the edges of $G$. For every piece $E$ with a small parent, $G^*$ contains the links of $E$ with all $p\in M_E$, also for $\abs{A_E}\le2$. For a piece $E$ with a large parent nothing changes: $G^*$ contains one link if $\abs{A_E}\le2$ or if $E$ has the number $0$, and otherwise the edge to the sibling before $E$. The property that is checked with~\cite{meta} is that no graph $G_Z$ has an $H$ minor. If the highest piece $E$ of $Z$ has $A_E\ne\emptyset$, its parent is large, and the copy of $Q$ at the further vertices is part of $G_Z$ also for $\abs{A_E}\le2$. Check \ref{e2} is omitted.

The bridges that are removed for the bound of the treewidth of $G^*$ are now only those at pieces $E$ with a large parent. If $E$ has a small parent $D$, the clique $A_E$ is in $T_D$ and in $T_E$, or, for a large $E$, is added to the tree on $N_E$. So the bound $\max(t_1,4)+1$ remains. The rules for the vertex number $i$ of $A_E$ are the same: if $E$ is the highest piece of $Z$ or a sibling at its hub, it is a further vertex, and otherwise the parent of $E$ is small and $G^*$ contains the links of $E$ with all $p\in M_E$.

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Completeness follows from Lemma~\ref{lem:allregions}(a) and Lemma~\ref{lem:faces} as in the proof of Theorem~\ref{thm:one}. For the soundness let all vertices accept. As in that proof the labels define the tree of pieces, the graphs $T_D$, in which $A_D$ and all $A_E$ are cliques, and the drawings of the large $T_D$. Let $G'$ be the graph on $V(G)$ with all firm edges. By \ref{d1}, each edge of $G$ is firm in the home $D$ of one of its ends, and its ends are in $N_D\cup A_D$. So $G$ is a subgraph of $G'$. By \ref{d6} no $G'_Z$ has an $H$ minor. So by Lemma~\ref{lem:allregions}(b) $G'$ has no $H$ minor, and neither has $G$.
\end{proof}

\section{Lean and scripts}\label{sec:lean}

The Lean files (Lean~4.36.0-rc1 with Mathlib) prove Theorem~\ref{thm:cross} (\lean{one\_cross\_certification}) and part (a) of Corollary~\ref{cor:cases} (\lean{small\_certification}), for words of bits and with one fixed local check for each $H$ and each bound $n^c$ of the identifiers. The hypotheses are the theorems of~\cite{onecrossing}, \cite{rs} and~\cite{meta}, named \lean{RobertsonSeymour}, \lean{ExcludedPlanar} and \lean{TreewidthLabels}. The check in Lean differs in some points from the one in Section~\ref{sec:cross}; for example, a planar torso is checked together with its adhesion set on a graph that has an additional vertex for each corner. The following lemmas of Section~\ref{sec:cross} are parts of this proof. The files use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
\begin{itemize}
\item \lean{Nested.card\_eq} and \lean{Nested.one}: Lemma~\ref{lem:sides}.
\item \lean{Piece.routes} and \lean{Piece.pairs}: Lemma~\ref{lem:walks} in the graph $X$ of its proof, and the part of its last statement that is needed for the numbers of requests. Each of the two walks uses at most one pair of vertices of $A_E$ at a child $E$. If $x$ or $y$ is single for $E$, this pair contains it, and the two walks do not have the same other vertex.
\item \lean{Tree.exists\_walks}: part (1) of Lemma~\ref{lem:crossload} for a $3$-connected graph $B$ with a tree of pieces as in Lemmas~\ref{lem:crossdec} and~\ref{lem:types}. The requests that do not come from other requests are given by the properties that they have for edges and links: at most one for each piece and each pair of its adhesion set, and for a piece $D$ other than the root at most one request to the children of $D$ that contains a given vertex of $A_D$, only if this vertex is new in the parent of $D$, and with its other vertex not in $A_D$. Then each request $xy$ to a piece $D$ has a walk in $B$ from $x$ to $y$ inside $C_D\cup A_D$ and a set of active vertices in $C_D$, such that every edge of a walk has an active end and every vertex is active on at most $136$ walks. The proof uses an invariant in place of the function $\Phi$. An example with a root, a step and a further piece satisfies all hypotheses.
\end{itemize}
The results of Sections~\ref{sec:further}, \ref{sec:one}, \ref{sec:k34} and~\ref{sec:notthree} are proved only in this text.

One script tests Lemma~\ref{lem:claw} on random $3$-connected graphs with $6$ to $9$ vertices: a graph with a vertex $z$ of degree $3$ is nonplanar if and only if $G-z$ has a double claw at the neighbours of $z$. Another script tests Lemma~\ref{lem:sides} on all nested pairs of separators with three vertices in random $3$-connected graphs with $7$ to $13$ vertices. A third script tests Lemma~\ref{lem:moving} for all sets $S$ and all divisions of the components on random nonplanar minors $H$ with at most $10$ vertices of graphs drawn with one crossing, without a $K_{3,4}$ minor. The Lean files and the scripts are available at \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/k5-minor-free-certification}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the Lean files and the check scripts, and to draft the text.

\end{document}